\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,graphicx}
\usepackage{txfonts}
\usepackage{microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Near-critical branching and end correlations in the same random Ising chain},pdfauthor={Mark Gladden - Astra 6.3}}
\definecolor{ink}{HTML}{184664}
\definecolor{aqua}{HTML}{007569}
\definecolor{rust}{HTML}{A4421D}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sech}{sech}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\cT}{\mathcal T}

\title{Near-critical branching and end correlations\\in the same random Ising chain}
\author{Mark Gladden - Astra 6.3\\\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Two geometric branching processes traverse a disordered transverse-field Ising chain in opposite directions. A large fall in the cumulative log bond-to-field ratio can deplete both populations. In the diffusive drift window we compare their joint survival probability conditional on the sample with the squared thermal end correlation of the free chain. The mean absolute difference is $o(1/n)$ when the deterministic population cap $K$ and inverse temperature $\beta$ give the same limiting value of $\log K/\sqrt n$ and $2\log\beta/\sqrt n$. Under disorder weighted by a positive power of the ground correlation, the cap retaining a fixed fraction of uncapped survival is the inverse square of the second fermion energy up to tight factors. We determine the free-end moment amplitudes from the two pinned ends, with critical ratio $\pi/2$. For multitype branching in a common time-dependent environment we also obtain finite and ultimate survival, width and total progeny throughout their near-critical windows from one critical amplitude. Our entrance law uses stationary finite-alphabet quasi-Bernoulli sources. For varying laws we assume uniform relative mixing near the critical model, with no prescribed rate.
\end{abstract}

\section{An adverse stretch in a shared environment}\label{sec:main}

Choose a sequence of positive bonds and transverse fields. Let a population move along the bonds, giving each parent a mean number of children equal to the squared ratio of the outgoing bond to the field at its site. Start a second population from the other end. A large drop in the cumulative log ratio hurts the forward population. The same stretch, traversed in reverse, also hurts the second population, up to an endpoint correction. How many particles must one be able to keep to preserve a given fraction of the chance that both populations cross?

A related experiment leaves the ends of the quantum chain free and measures their spin correlation. Which excitation determines how cold the chain must be to retain this signal? The two questions have a common answer on the disorder samples that carry the correlation moments. On these samples the net rise determines the first mode, whereas the largest internal fall controls the second mode and the loss due to a cap.

\subsection{Spin and population conventions}
For a stationary full-support law $p$ on letters in a finite alphabet assume that, for every pair of words,
\begin{equation}\label{eq:qb}
 c_0^{-1}p[u]p[w]\le p[uw]\le c_0 p[u]p[w].
\end{equation}
Here $p[w]$ denotes a cylinder probability. At site $i$ take positive $h_i,J_i^0$ as fixed functions of the letter. Assume $\xi_i=\log(J_i^0/h_i)$ is centered and nonconstant. Write
\[
 v=\lim_{n\to\infty} n^{-1}\Var\sum_{i=0}^{n-1}\xi_i,\qquad
 b_n=\sqrt{nv},\qquad J_i=J_i^0\exp(\lambda\sqrt{v/n}),\quad \lambda\in\R .
\]
The limit is strictly positive by \citet[Theorem~A]{pressure}, since the additive word observable is unbounded. The bond rescaling keeps $p$ fixed. Use fixed energy units and natural logarithms.

\noindent For $n\ge1$, on sites $0,\ldots,n$ define the Hamiltonian and its associated walk by
\begin{equation}\label{eq:ham}
 H=-\sum_{i=0}^n h_i Z_i-\sum_{i=0}^{n-1}J_i X_iX_{i+1},\qquad
 S_j=\sum_{i<j}\log(J_i/h_i),\qquad
 \Delta=\max_{0\le j\le k\le n}(S_j-S_k).
\end{equation}
$X_i,Y_i,Z_i$ denote Pauli matrices. The last bond is unused. Let $C_\beta$ be the Gibbs expectation of $X_0 X_n$ at inverse temperature $\beta>0$, tracing over both parities, and $C=C_\infty$ its ground-state value. Let $L$ be the ground expectation of $X_0$ with $h_n=0$ and $X_n=+1$ fixed, and $R$ the reflected quantity. Write $s_1<s_2<\cdots<s_{n+1}$ for the singular values of the lower bidiagonal matrix with diagonal $h_i$ and subdiagonal $-J_i$. Mode energies are $2s_j$. The least excitation energy preserving ground parity is $2(s_1+s_2)$.

Given the sample, start one particle at each end. Use independent reproduction between all parents, times and directions. Offspring numbers are geometric on $\{0,1,\ldots\}$ with means
\begin{equation}\label{eq:means}
 m_{i\to i+1}=(J_i/h_i)^2,\qquad
 m_{i+1\to i}=(J_i/h_{i+1})^2 .
\end{equation}
After each step retain the smaller of the offspring count and a positive integer cap, without looking at future descendants. For caps $K_+,K_-$, allowing infinity, let $U(K_+,K_-)$ be the conditional probability that both populations survive $n$ steps. Write $U(K)$ for equal caps and
\[
 K_\theta=\min\{K\ge1:U(K)\ge\theta U(\infty)\},\qquad 0<\theta<1.
\]
The uncapped identity $U(\infty)=(LR)^2$ follows from the surface formula and geometric composition. Free and pinned correlations can differ at finite $n$.

\subsection{Two ends and one threshold}
Take independent standard Brownian meanders $M,N$ of duration $1/2$, scaled in height by the square root of the duration. Put $Y=M(1/2)+N(1/2)$ and concatenate $M(t)$ and $Y-N(1-t)$ at the midpoint. Condition on both maxima being below $Y$. Write $\cB$ for the resulting path, $Y=\cB(1)$ under this conditioning, and
\[
 D=\max_{0\le t\le u\le1}(\cB(t)-\cB(u)),\qquad
 F(\lambda)=e^{-\lambda^2/2}+\sqrt{2\pi}\lambda\Phi(\lambda)
\]
with $\Phi$ the standard normal distribution function. Expectations involving $\cB$ use this conditional law at zero drift.

\begin{theorem}[Matched moments and capacity]\label{th:spin}
For every $q>0$ there are $A_q,B_q>0$, independent of $\lambda$, such that
\begin{equation}\label{eq:ones}
 \sqrt n\,\E L^q\longrightarrow A_q F(\lambda),\qquad
 \sqrt n\,\E R^q\longrightarrow B_q F(\lambda).
\end{equation}
For deterministic sequences of caps and inverse temperatures, if $\log\beta/b_n\to d$ and $\log\min(K_+,K_-)/(2b_n)\to d$ for the same $d\in[0,\infty]$, then
\begin{align}
 n\,\E\big|U(K_+,K_-)^{q/2}-C_\beta^q\big|&\longrightarrow 0,\label{eq:joint}\\
 n\,\E C_\beta^q&\longrightarrow
 \frac\pi2 A_q B_q\,\E[e^{\lambda Y-\lambda^2/2}\1_{\{D<d\}}].\label{eq:amplitude}
\end{align}
With both thresholds infinite we have $n\E|C^q-(LR)^q|\to0$. In particular at criticality $\E C^q/(\E L^q\,\E R^q)\to\pi/2$. For each fixed $0<\theta<1$, the sample-dependent cap satisfies, under the disorder law $\PP_q$ with density $C^q/\E C^q$,
\begin{equation}\label{eq:tight}
 \log K_\theta=2\Delta+O_{\PP_q}(1)=-2\log s_2+O_{\PP_q}(1).
\end{equation}
This also holds with just one direction capped. Jointly the interpolated $S_{nt}/b_n$, $-\log s_1/b_n$ and $-\log s_2/b_n$ converge under $\PP_q$ to $(\cB,Y,D)$ with density proportional to $e^{\lambda Y-\lambda^2/2}$.
\end{theorem}

For $q=2$ the population observable in \eqref{eq:joint} is an actual simultaneous survival probability. The absolute value is taken \emph{before} averaging over disorder. Equation~\eqref{eq:tight} is finer than convergence after division by $b_n$. It says that $K_\theta s_2^2$ and its reciprocal are tight. It neither fixes a deterministic prefactor nor compares entire response profiles on a bounded logarithmic interval. The dependence on $s_2$ also describes the scale of the parity-preserving gap, since $2s_2\le 2(s_1+s_2)\le4s_2$. The sample selection matters, as Figure~\ref{fig:drop} illustrates.

\begin{figure}[!ht]
\centering\begin{tikzpicture}[x=.74cm,y=.64cm,>=Stealth,font=\small,line cap=round,line join=round]
\foreach \i/\title in {0/Two separated rises,10/One isolated peak}{
 \begin{scope}[shift={(\i,0)}]
 \node[font=\small\bfseries,text=ink] at (4,4.92) {\title};
 \foreach \y in {1,2,3,4}{
   \draw[black!12] (0,\y)--(8,\y);
   \node[left,black!70] at (0,\y) {\y};
 }
 \draw[->,black!60] (0,0)--(8.6,0) node[right] {$j$};
 \draw[->,black!60] (0,0)--(0,4.42) node[above] {$S_j$};
 \foreach \x in {0,2,4,6,8} \node[below,black!70] at (\x,0){\x};
 \end{scope}
}
\draw[ink,line width=1.55pt] (0,0)--(3,3) (5,1)--(8,4) (10,0)--(14,4);
\draw[rust,line width=1.55pt] (3,3)--(5,1) (14,4)--(18,0);
\foreach \x/\y in {0/0,1/1,2/2,3/3,5/1,6/2,7/3,8/4,10/0,11/1,12/2,13/3,14/4}
 \fill[ink] (\x,\y) circle(1.65pt);
\foreach \x/\y in {4/2,15/3,16/2,17/1,18/0}
 \fill[rust] (\x,\y) circle(1.65pt);
\draw[densely dashed,rust] (3,3)--(5.25,3);
\draw[<->,rust] (5,2.94)--(5,1.06);
\node[anchor=west,rust,fill=white,inner sep=1.5pt] at (5.16,2.73) {$\Delta=2$};
\draw[<->,aqua] (14,.05)--(14,3.9);
\node[fill=white,inner sep=2pt,text=aqua] at (14,1.55) {$b=4$};
\end{tikzpicture}
\caption{Two paths with $h_i=1$. Left, the rises on $[0,3]$ and $[5,8]$ sum to the net rise plus $\Delta$. This is the pair of rises used by a two-row minor of the inverse fermion matrix. Right, a single peak has a severe capacity bottleneck but cannot support two disjoint rises with sum exceeding its height. Section~\ref{sec:cap} gives the resulting counterexample to a uniform spectral threshold.}
\label{fig:drop}
\end{figure}

\subsection{The population amplitude without a spin chain}\label{sec:model}
More generally let $r\to0$ index arbitrary sequences of models, including the fixed critical model. The stationary laws $p_r$ on one finite alphabet satisfy \eqref{eq:qb} uniformly and converge on cylinders to a full-support $p_0$. For positive-probability events $U,V$ on blocks of finite length separated by $g$ omitted letters let $\psi_r(g)$ be the supremum of $|p_r(U,V)/(p_r(U)p_r(V))-1|$. For varying laws assume
\begin{equation}\label{eq:psi}
 \lim_{g\to\infty}\limsup_{r\to0}\psi_r(g)=0 ,
\end{equation}
including the zero row. For a single law this follows from \eqref{eq:qb} by \cite[\S2.1]{pressure}.

At each generation the new letter specifies, for each of finitely many parent types, a law on vectors of nonnegative integer offspring counts. Given the letters, parents reproduce independently. The laws converge in distribution at zero for each letter and type. Assume uniformly bounded second moments of total offspring, uniformly positive probabilities of at least two offspring, and strictly positive entries in all limiting mean matrices. Start from one particle of type $i$. Write $Z_j$ for the row of counts, $N_j$ for its sum, $\tau=\inf\{j:N_j=0\}$ and $\PP_{r,i}$ for the law averaging both sources of randomness. With $M_r$ the mean matrix (parents index rows), put
\[
 P_{j,k}=M_r(x_{j+1})\cdots M_r(x_k),\quad
 m_k=e_i P_{0,k}\mathbf1,\quad L_k=\log m_k,\quad
 a=a_r=\lim_{k\to\infty} k^{-1}\E_r L_k.
\]
Empty products are identities. Here $L_k$ is a log mean, distinct from the end magnetization $L$. Assume $a_0=0$ and the zero-row log mean is unbounded over finite words. Let $\sigma^2=\lim_k k^{-1}\Var_0 L_k$. Section~\ref{sec:population} verifies that the drifts and $\sigma^2>0$ are well defined and independent of the initial type.

\begin{theorem}[One critical survival amplitude]\label{th:pop}
There is a constant $c_i\in(0,\infty)$ depending only on the critical model and initial type such that
\begin{align}
 \sqrt n\,\PP_{r,i}(\tau>n)&\longrightarrow c_i F(\lambda)
 &&\text{if }a\sqrt n/\sigma\to\lambda\in\R,\label{eq:finite}\\
 \PP_{r,i}(\tau=\infty)&\sim c_i\sqrt{2\pi}\,a/\sigma
 &&\text{if }a>0,\ r\to0.\label{eq:ultimate}
\end{align}
For $a\le0$ sufficiently near the critical model extinction is almost sure. For width $H_*=\sup_j N_j$ and total progeny $V_*=\sum_j N_j$, as $R_0\to\infty$ with $a\log R_0/\sigma^2\to u\in\R$,
\begin{equation}\label{eq:width}
 (\log R_0)\,\PP_{r,i}(H_*>R_0),\quad
 (\log R_0)\,\PP_{r,i}(V_*>R_0)
 \quad\longrightarrow\quad c_i\sigma\sqrt{\pi/2}\,\frac{2u}{1-e^{-2u}} .
\end{equation}
The quotient is one at zero. Restricting either event to finite trees replaces $u$ by $-|u|$.
\end{theorem}

The critical coefficient in \eqref{eq:finite} includes early extinction. It is specified by an infinite environment measure in \eqref{eq:Qi}. We also give the limiting conditioned tree, normalized population and path through extinction or escape. For a forward geometric process in \eqref{eq:means}, the log mean is precisely $2S_j$, so $\sigma=2\sqrt v$ and $a=2\lambda\sqrt{v/n}$. In particular $c_1=A_2$ in this case. The two-ended question needs more than the one-ended survival probability, since the two directions read the same letters.

\subsection{Prior results and scope}
For the pinned surface formula and its random-walk survival interpretation see Igl\'oi and Rieger \cite[Eq.~(2.10), \S III]{IR}. Young \cite[Eqs.~(17)--(21)]{Young} gives thermal spin determinants. Fisher and Young \cite[Eqs.~(86)--(87), \S IV.A]{FY} derived the inverse-length prediction and explained why the coefficient cannot be read off from the scaled log law. Their renormalization calculation already contains the drift dependence up to normalization. Dhar and Young \cite[Eqs.~(6), (12), Fig.~6]{DY} compared the free and surface observables numerically and analyzed an approximate reflecting walk.

Monthus \cite[Eq.~(63), \S VII.E]{Monthus} obtained the one-end drift factor in the Brownian setting and explicitly predicted equality of the leading canonical averages of $C$ and $LR$. Her Eq.~(125) also gives the Brownian ascending-bond transform used in Section~\ref{sec:draw}. We give the conversion of units there. For hard simple-walk ballot events even the factor $\pi/2$ follows from \citet[Theorem~3]{Ballot} and the one-sided ballot asymptotic. Our question is whether the discrete soft weights at two ends give this ratio for the free quantum observable, with its actual microscopic amplitudes. Appendix~\ref{sec:box} computes a coefficient for independent uniform bonds and fields, outside the bounded-log hypotheses above.

Kotowski and Vir\'ag \cite{KV} relate low-energy hopping spectra to Brownian wells. See Juh\'asz \cite{Juhasz} for lowest-gap bounds and Tang et al.\ \cite{Tang} for parity-restricted gaps. Kantha and Laflorencie \cite[Eqs.~(2.3), (2.11)]{KL} distinguish zero-mode norms from matrix elements between opposite parities. Kantha, Monthus and Laflorencie \cite[Eqs.~(2), (13)]{KML} use a walk with the opposite sign to study the parity gap and bulk memory. Here the second mode on samples selected by a static end correlation controls the thermal threshold.

The capped population uses the classical linear-fractional composition \cite[Eqs.~(7)--(9)]{Alsmeyer}. Galton--Watson censoring is studied in \cite{CG}, and reflected log-density fluctuations in time-dependent environments in \cite{VH,Wada}. Arapov \cite[Definition~1 and Theorem~1]{Arapov} studies simultaneous survival with synchronous pairs of environments. Here the reverse population reuses the forward bonds in reverse order, with different departure fields. At step $j$ the two populations use $(J_{j-1},J_{n-j})$. Step $n+1-j$ swaps this pair, even when the bonds are independent.

For critical branching, Afanasyev et al.\ \cite[Theorems~1.1, 1.3--1.5 and Corollary~1.6]{AGKV} prove survival and conditional functional limits in independent environments, allowing more general domains of attraction. See Vatutin and Dyakonova \cite{VD} and Le Page, Peign\'e and Pham \cite[Eq.~(2.3), Theorems~2.2--2.3]{LPP} for matrix products, Grama, Lauvergnat and Le Page \cite{GLL,GLL2} for Markov environments, and \cite{ADGP,Chen} for correlated models including long memory. For the quenched step, compare \cite[Notation~2.1 and Proposition~3.8]{LPP}. Their survival criterion and positivity of the normalized limit on survival require each parent type to have a uniform chance of no offspring and, separately for each target type, a uniform chance of at least two children of that type. Section~\ref{sec:quenched} uses positive mean entries and a uniform chance of at least two children in total, with the second moment bound of Section~\ref{sec:model}.

For a fixed critical single type with linear-fractional offspring in independent identically distributed environments, Afanasyev \cite[Theorems~1--2, Eq.~(19) and just after Eq.~(39)]{Af} already gives both tails in \eqref{eq:width} under his moment hypotheses. His survival coefficient $c_2$ corresponds to our $c_i$, and the common tail coefficient is $\sigma c_2\sqrt{\pi/2}$. Vatutin \cite[Theorems~3--4 and Remark~3]{Va} treats both tails for geometric offspring when the log mean lies in a stable domain of attraction with index below two. Our assumptions do not cover general long-memory laws. Xu \cite[Theorem~2.7]{Xu} treats one-sided exponential functionals of independent walks. For H\"older observables on Gibbs subshifts, Grama, Quint and Xiao \cite[Theorems~1.3 and 1.5]{GQX} give survival and a Rayleigh endpoint law integrated over starting heights. Wachtel's negative-drift ladder-epoch crossover \cite[Eq.~(46)]{Wachtel} has the factor $F(-u)$ in the Gaussian case. Moving barriers with ties need care here.

For almost critical arrays in independent environments, Kharlamov \cite[Assumption~4 and Theorem~2]{Kh24} proves equivalence to critical survival when, among other conditions, the cumulative log-mean perturbation through each $k\le n$ is bounded by $C k^{1/2-\delta}$ for some $\delta>0$ outside an event of probability $o(n^{-1/2})$. His companion paper \cite[Theorem~4]{Kh26} also gives equivalence when the critical log increments are multiplied by $1+\gamma_n$ with $\gamma_n\to0$, under its moment and convergence assumptions. A separate \href{https://www.mathnet.ru/ConfLogos/2386/2386-Abstracts.pdf}{Petrozavodsk conference abstract} by Kharlamov (2024, pp.~125--127) announces a survival ratio for subcritical displacements $-\sqrt n\,g(k/n)$, including the linear shape $g(t)=ct$, $c>0$, subject to further hypotheses left unspecified there.

One special case of the full multiplier in \eqref{eq:finite} also follows directly from the critical meander limit \cite[Theorem~1.5]{AGKV}. For independent identically distributed letters and one type, keep reproduction fixed and tilt the letter law by $e^{tX-\kappa(t)}$, where $X$ is the critical log mean, $\kappa(t)=\log\E_0 e^{tX}$ and $t=\lambda/(\sigma\sqrt n)$. Then $a=\kappa'(t)$ satisfies $a\sqrt n/\sigma\to\lambda$, $n\kappa(t)\to\lambda^2/2$ and the likelihood through $n$ is $e^{tL_n-n\kappa(t)}$. To pass to its conditional mean given $\tau>n$, split off the first step and take dyadic $1\le h<n$ and $x\ge1$. Under critical conditioning, the probability that
\[
 |L_{\min(2h,n)}-L_h|>x\sqrt n\,(h/n)^{1/4}
\]
is at most $C\sqrt{n/h}\exp(-c x^2\sqrt{n/h})$ by retaining only survival through $h$ in the numerator, then using the critical survival asymptotic and Hoeffding's inequality for the independent bounded increments that follow. Summing gives a Gaussian tail for $|L_n|/\sqrt n$ since the thresholds sum to $O(x\sqrt n)$. Thus the likelihood is uniformly integrable and its conditional mean tends to $\E e^{\lambda M_1-\lambda^2/2}=F(\lambda)$ for a unit meander $M$.

Our focus is the linked amplitudes for finite drift, escape and large populations when the zero-row environment fluctuations remain nondegenerate. Even in the independent one-type case $\E\log M_0=0$ then implies $\E M_0>1$, unlike the small-noise supercritical regimes in \citet{BK}. The proof uses the symbolic variance and half-measure results of Gladden and Astra 6.3 \cite{pressure}. We first establish the additional uniformity and path information required to use them here.

\section{An entrance law for changing word observables}\label{sec:word}
Use the sources of Section~\ref{sec:model}. Let $X_r$ be functions on finite words, zero on the empty word, converging pointwise to an unbounded $X_0$, with
\[
 |X_r(uw)-X_r(u)-X_r(w)|\le B,\qquad
 \lim_{k\to\infty} k^{-1}\E_r X_r(x_1\cdots x_k)=0 .
\]
Write $S_j=X_r(x_1\cdots x_j)$, temporarily using $S$ for this general centered process. Then $|\E_r S_j|\le B$ by repetition and stationarity. Steps are bounded by a common $J$. Let $\sigma^2=\lim_j\Var_0(S_j)/j>0$ by \cite[Theorem~A]{pressure}. Let $W$ be the positive-side measure of \cite[\S3, Proposition on the limit on each side of a split]{pressure} for $(p_0,X_0)$, choosing the sign so that $S_j\to+\infty$ under $W$. In particular, with $A(y)=\{\inf_{j\ge0} X_0(x_1\cdots x_j)\ge-y\}$,
\[
 W(A(y))\le C(1+y),\qquad W\bigg\{\sum_{j\ge0}e^{-t X_0(x_1\cdots x_j)}=\infty\bigg\}=0\quad(t>0).
\]
Constants $C,c$ in estimates can change from line to line.

Put $L_j=S_j+aj$, $A_k^a(y)=\{\min_{0\le j\le k} L_j\ge-y\}$, and let $\cL_n$ interpolate $L_j/(\sigma\sqrt n)$ at $j/n$. Call $y\ge0$ admissible if no nonempty word has $X_0$-value $-y$. Only countably many levels are excluded.

\begin{proposition}[Moving entrance]\label{pr:entry}
For $r\to0$, $a\sqrt n/\sigma\to\lambda\in\R$, admissible $y$, bounded cylinder tests $G$ and bounded continuous path tests $H$ on $C[0,1]$,
\begin{equation}\label{eq:entry}
 \sqrt n\,\E_r[G\1_{A_n^a(y)}H(\cL_n)]
 \longrightarrow \frac{\sigma}{2}\int_{A(y)}G\dd W\,
 \E[H(M)e^{\lambda M_1-\lambda^2/2}],
\end{equation}
where here $M$ is a time-one Brownian meander. The last expectation at $H=1$ equals $F(\lambda)$. For fixed $r=a=0$ every $y\ge0$ is allowed. Under $|a|\sqrt n\le D_0$ the following bound is uniform in $0\le k\le n$ and $y\ge0$. The subsequent limit holds for each fixed $y\ge0$ and $t>0$, including levels with ties.
\begin{align}
 p_r(A_k^a(y))&\le C_{D_0}(1+y)/\sqrt{k+1},\label{eq:bar}\\
 \lim_{l\to\infty}\limsup_{n\to\infty}\sqrt n\,
 \E_r\left[\1_{A_n^a(y)}\sum_{j=l}^n e^{-tL_j}\right]&=0 .\label{eq:late}
\end{align}
\end{proposition}

The admissibility condition in \eqref{eq:entry} matters even when $\lambda=0$. For the symmetric simple walk, $y=0$ and $a=-1/n^2$, survival requires $S_j>0$ at every positive time through $n$. Its probability is $\tfrac12 p_0(A_{n-1}^0(0))$, by removing the first up-step. Thus the limiting coefficient is half that for the fixed weak inequality.

\subsection{What transfers to a triangular array}\label{sec:diag}
Applying a fixed-row asymptotic separately to each row would give no error estimate at length $n$. First take $a=0$ and put $V_m^2=\Var_r S_m$, suppressing the row. The assertions below hold also after reversing the law and the words, or changing sign.

The fixed insertions of \cite[\S2.2]{pressure} can be chosen with $X_0(u)>3B+2$ and $X_0(w)<-3B-2$. Indeed an upper bound $H$ and a word of value below $-H-2B-1$ would give $S_n\le H-k$ at $k$ occurrences in disjoint prescribed slots, contradicting the bounded mean. Apply this argument to both signs. The inequalities with $2$ replaced by $1$ and the positive lower bounds on the two word probabilities persist. The record convolution and exponential maximum estimates of that section now have common constants, since they use only these words, $B,J$ and \eqref{eq:qb}. In particular
\begin{equation}\label{eq:max}
 V_m\asymp\sqrt m\ (m\ge m_0),\qquad
 \E_r\exp(c\max_{j\le m}|S_j|/\sqrt m)\le C\ (m\ge1).
\end{equation}
All divisions by $V_m$ below use $m\ge m_0$.

On any diagonal $m\to\infty$, $r\to0$, shifting a standardized block by one costs $O(1/\sqrt m)$ uniformly. For a centered test of that block with bounded first moment, the error in factoring against a preceding test of $L^1$ norm at most one is at most $c_0$ times the $L^1$ change under a shift by $g$, plus $\psi_r(g)$ times its first absolute moment, by cutting and shifting \cite[\S2.1]{pressure}. For standardized values and their characteristic functions the error therefore vanishes by \eqref{eq:psi}. Adjacent long blocks have vanishing standardized covariance. Splitting with error $B$ gives $V_{k+m}^2=(V_k^2+V_m^2)(1+o(1))$ for $\min(k,m)\to\infty$. Hence $V_{\lfloor sm\rfloor}/V_m\to\sqrt s$ for $s>0$, first by integer multiplication and division, then by rational bracketing and \eqref{eq:max} on the remainders.

For fixed $k$ the characteristic function of $S_m/V_m$ at $z$ thus differs by $o(1)$ from the $k$th power of that of a centered standardized block of length $\lfloor m/k\rfloor$ at $z/\sqrt k$. The latter base is $1-z^2/(2k)+O_z(k^{-3/2})$ by \eqref{eq:max}. Letting $k$ increase gives normal convergence. The same factorization on a fixed partition and the fourth-moment bound $C|s-t|^2$ for interpolated normalized increments give the Brownian functional limit. For this bound use \eqref{eq:max} on a fresh block and the defect, or the bounded slope on submesh intervals. In particular $\E_r\max_{j\le m} S_j/V_m\to\sqrt{2/\pi}$.

\subsection{Barrier and return bounds}
The following estimates apply also to the drifted walk. Reversing a word surviving at barrier $B$ gives a word with every suffix of value at least $-B$ in the reversed system. Its endpoint is within $2B$ of its running maximum. Appending the fixed positive insertion raises the maximum by at least one for all sufficiently small $|a|$. Sum the expected increases over starts, counting each one-step increase at most the insertion length times. By \eqref{eq:max} the result is $O_{D_0}(\sqrt{k+1})$ through $k$. Thus the cumulative survival probabilities at $B$ have this bound. For barrier $y$, split at a minimum. Every suffix of the prefix has value at most $B$, the endpoint is at least $-y$, and the remainder survives at $B$. The sum over prefix lengths of the probabilities of the two prefix requirements is $O(1+y)$ because the endpoint is within $2B$ of the running minimum, and appending the negative insertion reduces the minimum by at least one with uniformly positive probability. For each residue class modulo its length at most $\lceil y+2B\rceil+2$ such reductions can start with minimum above $-y-2B$. Cutting, summing over both lengths and using monotonicity proves \eqref{eq:bar}.

For $u\ge0$ take $h=\lceil C_1(1+y+u)^2\rceil$. For $h\le n$ the chance that a fresh $h$-word has $L_h<-y-u-B$ is bounded below by a positive constant depending on $D_0$ for large enough $C_1$. This follows from $|a|h\le D_0\sqrt h$, \eqref{eq:max} and the diagonal normal limit. Failure of uniform approximation for arbitrarily long blocks and arbitrarily small parameters would contradict that limit. At any visit with $L_j\le u$ on $A_j^a(y)$, the conditional probability of failure within $h$ further steps is thus bounded below by \eqref{eq:qb}. Summing differences of survival probabilities gives
\begin{equation}\label{eq:return}
 \sum_{j=l}^n p_r(A_j^a(y),L_j\le u)
 \le C_{D_0}h\,p_r(A_l^a(y))
 \le C_{D_0}h(1+y)/\sqrt{l+1}.
\end{equation}
When $h>n$ use monotonicity. At zero drift one may take the sum to infinity. For $a=0$ this yields the uniform cumulative late-visit bound
\begin{equation}\label{eq:cum}
 \frac1{V_n}\sum_{k=l}^n \E_r\left[\1_{A_k^0(y)}
       \sum_{j=l}^k e^{-t S_j}\right]\le C_{t,y}/\sqrt{l+1}.
\end{equation}
Indeed group $S_j\le0$ and $u-1<S_j\le u$, $u=1,2,\ldots$. For each group the suffix survives at $y+u+B$. Its cumulative cost is $O((1+y+u)\sqrt n)$ by \eqref{eq:bar}, and the polynomial factors in $u$ are summable with the exponential weights.

\subsection{Identification of the half measure and its scale}
Let $Z_k(t)=\sum_{j=0}^k e^{-tS_j}$, $U_k(t)=1/Z_k(t)$ and write $Z(t),U(t)$ for the infinite zero-row versions. Grouping by integer depth $-\min_{j\le k}S_j$ in \eqref{eq:bar} shows that $V_n^{-1}\sum_{k\le n}\E_r U_k(t)^b$ is bounded for each $t,b>0$, with uniformly vanishing contribution from depths above $y$ as $y\to\infty$. Take a weak subsequential limit $\nu$ of
\[
 \nu_n=V_n^{-1}\sum_{k=0}^n U_k(1)\,p_r .
\]
The space of infinite words is compact. Keeping the length index on the summands, we can attach $Z_{k-d}(t,T^d x)$ for any finite list of fixed shifts $d$ and parameters $t>0$, where $T$ is the shift. Short lengths have negligible mass. Each fixed truncation converges uniformly as a cylinder function. The tails vanish in measure by \eqref{eq:cum}, $|S_{j+d}-S_j\circ T^d|\le dJ+B$ and the depth bound. Thus the joint limits are the corresponding infinite sums. Indeed the mass of a fixed tail error goes to zero uniformly in the horizon, so successive finite truncations form a Cauchy sequence in measure under $\nu$. Since they increase, the limit is finite almost everywhere. Put $W'=\nu/U(1)$ on $\{U(1)>0\}$, zero elsewhere. This is $\sigma$-finite by restriction to $U(1)\ge1/m$, $m=1,2,\ldots$.

We record the details needed to apply uniqueness in \cite[\S3.3]{pressure}. For any bounded cylinder test $G$, with $y$ admissible in the second limit,
\begin{align}
 V_n^{-1}\sum_{k\le n}\E_r[G U_k(t)^b]&\longrightarrow\int G U(t)^b\dd W',\label{eq:weight}\\
 V_n^{-1}\sum_{k\le n}\E_r[G\1_{A_k^0(y)}]&\longrightarrow\int_{A(y)} G\dd W'.\label{eq:cumb}
\end{align}
For the first, divide the target weight by $\max(U_k(1),\delta)$ under $\nu_n$. On depth at most $y$ the lost unweighted mass is at most
$\delta V_n^{-1}\sum_{k\le n}\E_r[\1_{A_k^0(y)} Z_k(1)]\le C_y\delta$
by \eqref{eq:cum} and \eqref{eq:bar}. On deeper paths use the target power bound. For the second, use the same denominator with the fixed truncated event $A_l^0(y)$, eventually constant on each $l$-word by admissibility. Its excess over $A_k^0(y)$ for $k\ge l$ costs at most $\delta^{-1}$ times the weighted mass of a late visit below zero at any fixed deeper barrier, plus $\delta^{-1}$ times the weighted tail beyond that barrier. Use \eqref{eq:cum}, then send the deeper barrier to infinity and $\delta$ to zero. This proves \eqref{eq:cumb} and $W'(A(y))\le C(1+y)$, extending the bound by inclusion to all levels. At fixed zero parameters no admissibility condition is needed.

The ratio $U_{k-d}(1,T^dx)/U_k(1,x)$ is bounded by $de^{dJ}+e^{dJ+B}$. Its joint limit, stationarity and a cut after a fixed prefix $w$ of length $d$ give
\[
 T_* W'=W',\qquad
 c_0^{-1}p_0[w]W'(E)\le W'([w]\cap T^{-d}E)\le c_0p_0[w]W'(E).
\]
Indeed test first with $U(1)G$ on the shifted space. The shifted sum ends at $n-d$, which costs $O(d/V_n)$, and $p_r[w]\to p_0[w]$. Extend the finite weighted measures from cylinders and divide by the positive shifted weight. The uniqueness argument in \cite[\S3.3]{pressure} applies to $W'+W$. It requires these two properties, the linear barrier bound, escape to $+\infty$ and integrability and almost sure positivity of $U(1)$. All have just been checked, using \eqref{eq:weight} for integrability. Hence $W'$ is proportional to $W$.

To fix the factor reverse this oriented row once more, with values $D_j$. Then $Q_k=e^{tD_k}/\sum_{j\le k}e^{tD_j}$ is within factors $e^{\pm tB}$ of $U_k(t)$ on the reversed $k$-word. For $k\ge\lceil1/t\rceil$ it is $O(t)$ by the step bound. The sum of $-\log(1-Q_k)$ over $1\le k\le n$ equals $\log\sum_{j\le n}e^{tD_j}$. Take expectations, divide by $V_n$ and use the maximum limit and \eqref{eq:weight}. The fixed initial omissions vanish, so $\int U(t)\dd W'=t\sqrt{2/\pi}\,e^{O(t)}$ as $t\downarrow0$, the same normalization as \cite[\S3.4]{pressure}. This proves $W'=W$ on every diagonal.

Finally the two orientations used at a maximum are the reversed word with the same sign and the forward word with reversed sign. Write superscripts $-,+$ for these sides. For independent sides set $H_0(u,v)=(1/u+1/v-1)^{-1}$. At fixed $t>0$,
\[
 V_n^{-2}\sum_{k+m\le n}\E_{\rm ind}H_0(U_k^-(t),U_m^+(t))
 \longrightarrow D_t=\frac{\pi}{4}\int H_0(U^-(t),U^+(t))\dd W^-\dd W^+ .
\]
Indeed the measures $V_n^{-1}\sum_{k\le n}\E_r[U_k(t)\delta_{(k/n,U_k(t))}]$ converge to $\mathrm d\sqrt s$ times the image of $U(t)W$ by $U(t)$, by powers in \eqref{eq:weight} and $V_{\lfloor sn\rfloor}/V_n\to\sqrt s$. The length triangle has mass $\pi/4$ and null boundary. The remaining integrand $(u+v-uv)^{-1}$ has bounded $3/2$ moment by $(uv)^{-3/4}$ and the power bound at $1/4$. In particular $0<D_t<\infty$ and this is the same number as on the zero row.

For actual words the split weight $e^{tS_k}/\sum_{j\le k+m}e^{tS_j}$ is within factors $e^{\pm tB}$ of $H_0$ on the two adjacent halves. Delete $g$ letters just to the right. For $0<t\le1$ and $m-g\ge\lceil1/t\rceil$ the shortened right sum is at least $e^{-J}/t$. The retained terms change by factors bounded by $e^{t(gJ+B)}$ in both directions, and the omitted terms total at most $ge^{tgJ}$. Thus the relative comparison costs $e^{\pm Ct(g+1)}$. Short right lengths cost $O_{g,t}(V_n)$ in the sum by the left weight bound. Sum over the triangle, use \eqref{eq:psi} on the separated sides and the fact that split weights sum to one at each length. Every cluster value of $n/V_n^2$, including $\sigma^{-2}$, lies between
\[
 e^{-Ct(g+1)}(1-\chi_g)D_t
 \quad\text{and}\quad e^{Ct(g+1)}(1+\chi_g)D_t
\]
for any $\limsup_{r\to0}\psi_r(g)<\chi_g<1$. Divide the bounds, send $t\downarrow0$ first and then $g\to\infty$ with $\chi_g\to0$. This gives $V_n/\sqrt n\to\sigma$.

For $G\ge0$ the sum in \eqref{eq:cumb} through $\lfloor sn\rfloor$ divided by $\sqrt n$ therefore tends to $\sigma\sqrt s\int_{A(y)}G\dd W$. Left and right difference quotients at $s=1$ bound the individual term by monotonicity \emph{within the row}. Taking differences gives \eqref{eq:entry} for $a=0$, $H=1$ and signed tests as well.

\subsection{Late returns and the initial barrier}
For \eqref{eq:late} fix $u\ge0$. For $l\le j\le n/2$ impose survival of the suffix after $j$ at barrier $y+u+B$ when $L_j\le u$. Equations~\eqref{eq:qb}, \eqref{eq:bar} and \eqref{eq:return} bound the total contribution of these $j$ to $\sqrt n\sum p_r(A_n^a(y),L_j\le u)$ by $C_{D_0,y}(1+u)^3/\sqrt{l+1}$.

For $j>n/2$ cut the first $j$ letters in thirds. The first third survives at $y$, and every suffix of the last third has value at most $y+u+B$, since $L_j\le u$ and all earlier values exceed or equal $-y$. The reversed negation therefore survives at $y+u+B$. Two applications of \eqref{eq:qb} allow us to upper bound the probability using independent thirds. After the outer words are fixed the middle value must lie in an interval of length $y+u+4B$. Its largest such interval probability tends to zero for fixed $y,u$, by the centered triangular normal limit and the continuity of the Gaussian law, with the deterministic drift absorbed in the interval location. Denote this factor by $\eta_{j,r}\le1$. Applying \eqref{eq:bar} also to the suffix after $j$ gives
\[
 p_r(A_n^a(y),L_j\le u)\le
 \frac{C_{D_0,y}(1+u)^2\eta_{j,r}}{(j+1)\sqrt{n-j+1}} .
\]
The sum over this range times $\sqrt n$ tends to zero and is bounded by a polynomial in $u$. Group $L_j\le0$ with weight $e^{ty}$ and $u-1<L_j\le u$ with weight $e^{t(1-u)}$ for positive integers $u$. Summation proves \eqref{eq:late}.

We also use the following estimate with $b=|a|$ and $R_k^*=\max_{j\le k}|S_j|+bk$,
\begin{equation}\label{eq:moment}
 \E_r[\1_{A_k^b(y)} (R_k^*)^2]\le C_{D_0}(1+y)\sqrt k\qquad(1\le k\le n). 
\end{equation}
Split $[0,k]$ into the first step and successive dyadic blocks $[h,\min(2h,k)]$, $h=1,2,4,\ldots<k$. The maximum of the absolute changes from $S_h$ on a block is bounded by $B$ plus a fresh absolute maximum. Its squared integral on $A_k^b(y)$ is at most $C h\,p_r(A_h^b(y))\le C_{D_0}(1+y)\sqrt h$ by \eqref{eq:qb} and \eqref{eq:bar}. Sum the $L^2$ norms over blocks. The drift term obeys the same estimate directly. This proves \eqref{eq:moment}, also for $R_{2k}^*$ on the same event by one additional block.

\subsection{Replacing the initial survival event}

Fix admissible $y$, $0<\epsilon<1/4$, $k=\lfloor\epsilon n\rfloor$, $b=|a|$. Then
\begin{equation}\label{eq:swap}
 \limsup_n \sqrt{k}\ p_r(A_k^b(y)\setminus A_k^{-b}(y))
 \le C_{D_0,y}\sqrt\epsilon . 
\end{equation}
Indeed a discrepancy is a visit $j$ with $S_j-bj<-y$ while the plus walk survives through $k$. For any fixed integer $h_0$ no such visit through $h_0$ occurs for large $n$ by admissibility and convergence on finite words. In the fixed zero-drift case \eqref{eq:swap} is trivial. For dyadic $h\ge h_0$ consider $h\le j<2h$ with $j\le k/2$ and stop at the first such visit in this interval. The prefix through $h$ must survive the plus barrier. At the stopping time the plus height above the barrier is at most $4bh$. The remainder of length at least $k/2$ must survive at barrier $4bh+B$. The conditional upper bound from \eqref{eq:qb} at a stop follows by summation over stopped words. Thus the cost is at most $C_{D_0,y}(1+bh)/\sqrt{hk}$. Summing over dyadic $h$ (take $h_0$ dyadic) gives $C_{D_0,y}(h_0^{-1/2}+b\sqrt k)/\sqrt k$.

For $j>k/2$, survival through $m=\lfloor k/2\rfloor$ is necessary, and the minimum of $S$ over $[m,k]$ must lie in $[-y-bk,-y+bk]$. With the prefix fixed this forces the suffix minimum into an interval of length $2bk+2B$. By the triangular functional limit and the bounded density of the Brownian minimum from reflection, the interval probability is uniformly at most $C b\sqrt k+o(1)$. \eqref{eq:qb} and \eqref{eq:bar} supply the extra $C_{D_0,y}/\sqrt k$. First send $n\to\infty$, then $h_0\to\infty$, proving \eqref{eq:swap}.

Keep the actual survival requirement from time $k$ through $n$, including $k$ itself, and replace the initial requirement $A_k^a(y)$ by $A_k^0(y)$. The discrepancy in any test bounded by one, multiplied by $\sqrt n$, costs at most
\[
 C_{D_0,y} \E_r[\1_{A_k^b(y)\setminus A_k^{-b}(y)}(1+R_k^*)].
\]
This follows from the necessary suffix survival at $y+R_k^*+B$ and \eqref{eq:bar}. By \eqref{eq:moment}, \eqref{eq:swap} and Cauchy--Schwarz its upper limit is $O_{D_0,y}(\epsilon^{1/4})$.

\subsection{Brownian entrance and the terminal test}\label{sec:terminal}

It suffices to take bounded Lipschitz $H$ and nonnegative bounded cylinder $G$. Fix $\epsilon,k$ as above, and put $s=k/n$. In the path test first add $y/(\sigma\sqrt n)$ everywhere and replace the prefix by the straight line from zero to
\[
 x=(y+S_k+ak)/(\sigma\sqrt n).
\]
On the remaining interval keep the shifted actual path. For fixed $\epsilon$ the vertical shift costs $o(1)$ in the scaled expression by \eqref{eq:bar}. The straight replacement costs $O_{D_0,y,H,G}(\sqrt\epsilon)+o(1)$ by \eqref{eq:moment}, since the conditional probability of remaining survival is bounded by $C(1+R_k^*)/\sqrt n$ and the sup error is at most $C(y+R_k^*)/\sqrt n$. The same estimates apply to the centered comparison.

Given the first $k$ letters, the future trajectory of centered increments divided by $\sigma\sqrt n$ has the Brownian limit over the remaining interval uniformly over the prefix. In fact, deleting a fixed gap of $g$ letters and using the fresh word on the remainder changes the interpolated path by at most $(gJ+2B)/(\sigma\sqrt n)$, with a flat initial gap for the centered path. The conditional law of the remaining word differs from the ordinary one by at most $\psi_r(g)$ in total variation. Take $n\to\infty$ first, then $g\to\infty$. The approximation includes the survival indicator because the limiting minimum of Brownian motion plus deterministic drift over a positive-length interval has a continuous law, including no atom at the starting level. This follows by reflection and equivalence of the drifted and undrifted laws on this finite interval. Uniformity in the starting height on compact sets follows by a subsequence argument. The defect at the cut costs at most $B/(\sigma\sqrt n)$.

For $x\ge0$ let $K_{\lambda,\epsilon}^H(x)$ be the expectation for Brownian motion starting at $x$ at time $\epsilon$, running with drift $\lambda$ for $1-\epsilon$ units of time, of $H$ on the path with the initial straight line attached, counting paths that cross below zero in the Brownian part with weight zero. Put $K=0$ at negative $x$ as well. With these replacements the scaled expression at fixed $\epsilon$ is
\begin{equation}\label{eq:kern}
 \sqrt n\,\E_r[G\1_{A_k^0(y)} K_{\lambda,\epsilon}^H(x)] + o(1). 
\end{equation}
The mass factor before the kernel is $O_{D_0,y,G}(1/\sqrt\epsilon)$ for fixed $\epsilon$. Tightness of $x$ there follows from \eqref{eq:moment}, justifying the compact truncation in the conditional convergence. The rounding $s\to\epsilon$ uses continuity of the interpolated line operation at positive length.

The precise Brownian entrance calculation is
\begin{equation}\label{eq:bessel}
 \frac{K_{\lambda,\epsilon}^H(x)}x \longrightarrow
 \sqrt{2/\pi}\,\E[H(M)e^{\lambda M_1-\lambda^2/2}]
 \qquad(x\downarrow0,\ \epsilon\downarrow0). 
\end{equation}
To verify it, let $R^x$ be the length of a three-dimensional Brownian motion started at $(x,0,0)$. Its transition density at $z>0$ is $(z/x)(\phi_t(z-x)-\phi_t(z+x))$, by integrating the three-dimensional Gaussian on spheres, where $\phi_t$ is the centered variance-$t$ normal density. Reflection identifies the bracket as the killed Brownian density. Telescoping $z/x$ at finite meshes and a monotone class argument give the killed path integral divided by $x$ as expectation on $R^x$ weighted by $1/R^x_{1-\epsilon}$. For drift multiply also by $\exp\{\lambda(R^x_{1-\epsilon}-x)-\lambda^2(1-\epsilon)/2\}$ by Gaussian exponential tilting on each mesh. Couple all $R^x$ by the same Brownian motion. The paths after the prefix line converge uniformly to $R^0$ as $x,\epsilon\to0$. The weights are uniformly integrable, by the bounded three-dimensional density near zero (even inverse squares are integrable) and Gaussian tails for bounded starting points and durations near one. At zero the measure $\sqrt{\pi/2}\,dP(R^0)/R^0_1$ is the standard Brownian meander law by the same killed-law limit and has Rayleigh endpoint density $z e^{-z^2/2}$ on $z>0$. This proves \eqref{eq:bessel}. It also gives $|K_{\lambda,\epsilon}^H(x)|\le C_{\lambda,H}x_+$ for $\epsilon<1/4$ by bounded weights in expectation for $x\le1$ and boundedness of $H$ for larger $x$.

Compare \eqref{eq:kern} with its centered counterpart using $H=1,\lambda=0$ and $x_0=(y+S_k)/(\sigma\sqrt n)\ge0$ on $A_k^0(y)$. On this event $|x_+-x_0|\le C_{D_0}\epsilon$, so replacing $x_+$ by $x_0$ in a linear term costs $O(\sqrt\epsilon)$ after scaling. Also
\[
 \sqrt n \E_r[\1_{A_k^0(y)}(x_++x_0)]\le C,\qquad
 \sqrt n \E_r[\1_{A_k^0(y)}(x_+^2+x_0^2)]\le C\sqrt\epsilon+o(1)
\]
by \eqref{eq:bar}, \eqref{eq:moment} and Cauchy--Schwarz. Hence one may replace each kernel by its linear term from \eqref{eq:bessel} with vanishing error in the successive limits. For $x_+$ or $x_0$ exceeding a fixed small threshold use the second moment, and below it use the first moment. We have already evaluated the centered expression at $H=1$. Multiplying it by the ratio of the coefficients in \eqref{eq:bessel} proves \eqref{eq:entry}. Bounded Lipschitz tests characterize weak convergence of the finite measures, giving the stated continuous tests.

Integrating the Rayleigh density against the tilt gives $F(\lambda)$, completing Proposition~\ref{pr:entry}. We will use the same argument on any fixed time interval by Brownian scaling.

\section{From the log mean to surviving families}\label{sec:population}
Uniform integrability of the first moments gives entrywise convergence of the mean matrices, so all entries lie in a common $[\alpha,\beta]\subset(0,\infty)$ for small parameters. Comparing row sums using the first matrix shows that means from any two initial types have ratio in $[\alpha/\beta,\beta/\alpha]$. Hence $L_k$ has bounded steps and concatenation defect $B=\log(\beta/\alpha)$. Subadditivity and superadditivity with this defect give $|a_r-k^{-1}\E_r L_k|\le B/k$. In particular $a_r$ is independent of type and continuous at zero. It is also the almost sure growth rate of the conditional mean by the subadditive ergodic theorem applied after adding $B$, since \eqref{eq:qb} implies ergodicity. Apply Proposition~\ref{pr:entry} to $S_k=L_k-a_r k$. The limiting standard deviation per square root of time is common to all types by the bounded log difference.

Write $W_i$ for its zero-row measure and $\mathbf P_{r,x,i}$ for the branching law conditional on the letters $x$. Define
\begin{equation}\label{eq:Qi}
 c_i=\frac{\sigma}{2}\int\mathbf P_{0,x,i}(\tau=\infty)\,W_i(\mathrm dx),
 \qquad Q_i(\mathrm dx,\mathrm d\cT)
 =\frac{\sigma}{2c_i}\,\1_{\{\tau=\infty\}}\,W_i(\mathrm dx)\,
 \mathbf P_{0,x,i}(\mathrm d\cT),
\end{equation}
where $\cT$ is the entire labeled family tree. The next estimates show that $Q_i$ is a probability even though the ordinary critical population dies out.

\subsection{A quenched limit positive exactly on survival}\label{sec:quenched}
Fix the environment. Constants in the following estimates are uniform over environments and small perturbations. We suppress $r$ in the conditional law. For a single individual at time $j$ of any type $h$ its expected number at $k$ satisfies
\[
 m_{j,k}^h=e_hP_{j,k}\mathbf1\asymp m_k/m_j .
\]
Write $\alpha_j=e_iP_{0,j}/m_j$ and for $j\le k$ put $b_{j,k}=P_{j,k}\mathbf1/(\alpha_jP_{j,k}\mathbf1)$. The coordinates are bounded above and below. There are column limits $b_j$ with $\|b_{j,k}-b_j\|\le C\rho^{k-j}$, $0<\rho<1$. Indeed, for positive columns $v,w$, the coordinates of $Mv/Mw$ (coordinatewise division) are weighted averages of $v_h/w_h$ with weights $M_{lh}w_h/(Mw)_l$. Each row of weights dominates $(\alpha/\beta)w_h/\sum w_h$, so oscillation contracts by $1-\alpha/\beta$. To compare two horizons $k'\ge k$, normalize $P_{k,k'}\mathbf1$ first to have minimum one, hence bounded maximum, and compare to $\mathbf1$ through $P_{j,k}$. The resulting ratio has exponentially small oscillation and stays bounded below by one. Normalizing both by the same row functional $\alpha_j$ gives the stated estimate, with any slightly larger contraction factor if needed.

The centered innovations $D_j=Z_j-Z_{j-1}M_r(x_j)$ are orthogonal martingale differences in the conditional branching law and $\E_x\|D_j\|^2\le C m_{j-1}\le C' m_j$ by independent reproduction and bounded second moments. With $R_k=N_k/m_k$,
\[
 R_k=1+\sum_{j=1}^k D_j b_{j,k}/m_j,\qquad
 B_k=1+\sum_{j=1}^k D_j b_j/m_j=Z_k b_k/m_k .
\]
The last identity follows by substituting $Z_k=e_iP_{0,k}+\sum D_jP_{j,k}$ and passing the column normalization to the infinite horizon. Thus $B_k$ is a nonnegative martingale. Orthogonality, the geometric bound and the maximal $L^2$ inequality give
\begin{equation}\label{eq:maximal}
 \E_x\sup_{l\le k\le n}|R_k-R_l|^2
 \le C\left(\sum_{j=l+1}^n m_j^{-1}
           +\sum_{j=1}^l \rho^{2(l-j)}m_j^{-1}\right). 
\end{equation}
In detail, use the maximal inequality on $B_k-B_l$ and bound the squared supremum of $R_k-B_k$ by the sum of its squares over $k\ge l$ through $n$. Exchange the $j,k$ sums and sum the geometric series. Also $\E_x R_k^2\le C\sum_{j=0}^k 1/m_j$. If $\sum m_j^{-1}<\infty$, the martingale converges in $L^2$ and almost surely, and $\sum_k \E_x(R_k-B_k)^2<\infty$. Thus $R_k$ has the same limit $R_\infty$, with mean one and second moment bounded by $C\sum m_j^{-1}$.

For every $k$ the conditional survival probability satisfies
\begin{equation}\label{eq:sandwich}
 \frac{c}{\sum_{j=0}^k m_j^{-1}}\le \mathbf P_{x,i}(\tau>k)
 \le\frac{C}{\sum_{j=0}^k m_j^{-1}}. 
\end{equation}
The lower bound is the preceding second moment inequality. For the upper let $q_j(h)$ be the probability of descendants at $k$ from one type-$h$ particle at $j$, $q_k=\mathbf1$. Each parent has probability bounded below of a child of any specified type, by its mean and second moment. Therefore $\min q_j\ge c\max q_j$ by comparison with $\max q_{j+1}$ and the union bound. The excess $(M_r(x_{j+1})q_{j+1})_h-q_j(h)$ is the expected number of successful children minus the probability of at least one. It is at least $c(\max q_{j+1})^2$ from the event that at least two children are born and the first two both have descendants at $k$. With $v_j=e_iP_{0,j}q_j$ we obtain $v_{j+1}-v_j\ge c m_j(\max q_{j+1})^2\ge c'v_{j+1}^2/m_j$. Telescope $1/v_j-1/v_{j+1}\ge c'/m_j$, using $v_k=m_k$.

If $\sum 1/m_j<\infty$, the probability that $R_\infty>0$ is at least $c/(\sum 1/m_j)$ by its two moments. By \eqref{eq:sandwich} it is therefore at least a uniform positive multiple of survival forever, also for every subtree. At generation $l$ the limiting normalized contribution of each individual is its own normalized limit times $b_l(h)/m_l>0$, by the column convergence. Conditional on this generation the subtrees are independent. The probability at least one has positive limit is at least the same fixed multiple of the probability at least one survives, using $1-\prod(1-cq_h)\ge c(1-\prod(1-q_h))$ for $0<c\le1$ (independent thinning of successes). Martingale convergence of both conditional probabilities as $l\to\infty$ implies $R_\infty>0$ almost surely on survival. The reverse implication is immediate.

Under $W_i$, $\sum m_j^{-1}<\infty$ almost everywhere by the half-measure property in Section~\ref{sec:word}. Thus \eqref{eq:sandwich} gives positivity of \eqref{eq:Qi}. Its finiteness follows directly from $\mathbf P_{x,i}(\tau=\infty)\le\inf_j m_j$ and $W_i(A(y))\le C(1+y)$ by grouping depths in unit intervals. Under $Q_i$ the limiting $R_\infty$ is strictly positive.

\begin{proposition}[Conditioned family and future]\label{pr:tree}
Suppose $a\sqrt n/\sigma\to\lambda\in\R$. For any $s>0$ restrict $\sqrt n\,\PP_{r,i}$ to $\tau>\lfloor ns\rfloor$. In the limit its mass is
\begin{equation}\label{eq:mass}
 c_i\,s^{-1/2} F(\lambda\sqrt s). 
\end{equation}

After normalization, the environment and tree converge locally to $Q_i$. Jointly, $(R_j)_{j\ge0}$ frozen at $\lfloor ns\rfloor$ converges in the supremum norm on convergent sequences to the entire critical sequence under $Q_i$. Independently of these limiting data, the interpolated $\log(1+N_{\lfloor nt\rfloor})/(\sigma\sqrt n)$ converges locally uniformly in law, jointly with $\tau/n\in[0,\infty]$, to the following path and its lifetime.

On $[0,s]$ use a time-one meander tilted by $e^{\lambda\sqrt s M_1-\lambda^2s/2}/F(\lambda\sqrt s)$, stretched by $s$ in time and $\sqrt s$ in height. Through $\lfloor ns\rfloor$, extending constantly to time $s$, the scaled $L$ and $\log N$ converge jointly to this same meander. Continue the meander independently from its endpoint by Brownian motion with drift $\lambda$, stopping and staying at zero on its first hit. The lifetime is that absolute hitting time or infinity. The unnormalized endpoint density at $s$, per unit $c_i$, is
\begin{equation}\label{eq:entrance}
 \frac{x}{s^{3/2}}\exp[-(x-\lambda s)^2/(2s)]\,dx,\qquad x>0. 
\end{equation}
\end{proposition}
\subsection{Replacing a barrier by actual survival}
Fix an admissible $y$. Work first with finite measures on environment and branching paths given by
\[
 \sqrt n\,\1_{A_n^a(y)}\,p_r(dx)\,\mathbf P_{r,x,i}(d\mathcal T).
\]
By \eqref{eq:entry}, local data together with the path $L/(\sigma\sqrt n)$ converge to the product of
$\frac{\sigma}{2}\1_{A(y)}W_i(dx)\mathbf P_{0,x,i}(d\mathcal T)$
and the tilted meander measure of mass $F(\lambda)$. Indeed a fixed tree through finite depth uses only finitely many word coordinates. For a fixed word the finite tree law converges in total variation, by pointwise convergence of its countable atom probabilities to a probability law. Finite truncations of $R_k$ are therefore included, as their means converge on each word.

Equip finite tree restrictions with the discrete topology and full trees with the resulting local topology. The cylinder limits give tightness by choosing finite sets at each depth with summable probability errors. The normalized sequence, extended constantly at $n$, converges jointly in the space of convergent sequences. To see this, freeze first at $l$. The squared sup error integrated against the finite measures tends to zero as $n\to\infty$ then $l\to\infty$, by \eqref{eq:maximal} and \eqref{eq:late}. In the geometric term of \eqref{eq:maximal}, indices $j\le l/2$ have $m_j^{-1}\le e^y$ on survival of the barrier and exponentially small coefficients. The remaining indices are included in the late sum. The limiting sequence converges by Section~\ref{sec:quenched}, giving the assertion by approximation.

Now impose $\tau>n$. For an upper approximation use $\tau>l$ with $l$ fixed. This converges with the other data and decreases to eternal survival in the limiting measure. For a lower approximation use any continuous cutoff between zero and one on $R_n$ vanishing near zero. The terminal value is the limit-coordinate functional of the extended sequence, continuous for the sup norm. Increasing these cutoffs to $\1_{\{R_\infty>0\}}$ gives the same limit by Section~\ref{sec:quenched}. This sandwich applies to each bounded nonnegative continuous test. Finally remove the barrier along admissible $y\to\infty$. The discarded mass is at most
\[
 C\sum_{h\ge\lfloor y\rfloor}e^{-h}(2+h)
\]
uniformly, since conditional survival is at most $\min_{0\le j\le n}m_j$ and \eqref{eq:bar} bounds the probability of the corresponding depth band. The limiting measure has the same tail control.

This proves \eqref{eq:finite} and the asserted joint convergence. The limit normalized sequence on survival has positive infimum and finite supremum, since each coordinate and the limit are positive. The supremum norm convergence in law therefore implies $\sup_{j\le n}|\log R_j|=O_{\mathbb P}(1)$ under the conditioned law. This proves the population-path assertion through the observation time.

\subsection{Continuing past the observation time}
Take $k=\lfloor ns\rfloor$. Applying the preceding conclusion at $k$ gives \eqref{eq:mass} and the path to $s$ with endpoint density \eqref{eq:entrance}. Given the observed prefix including tree data, future environment tests depend conditionally only on the environment prefix. The gap argument in Section~\ref{sec:terminal} gives a fresh Brownian limit for the subsequent scaled $L$ increments, independently of the observed limiting data on each fixed time interval. The cut costs at most $B$. Call the resulting continuous unabsorbed path $b$.

We justify the absorption rule. On every bounded time horizon, under $\tau>k$ the probability that some $N_j>m_j e^{\eta\sqrt n}$ is $o(1)$ for any $\eta>0$, by conditional Markov, a union bound and \eqref{eq:finite}. Also the probability of any $N_j>0$ at $L_j<-\eta\sqrt n$ is $o(1)$ by the same argument. On the other hand, given the environment and $Z_k$, the conditional mean $\mu_j$ at time $j\ge k$ is comparable to $N_km_j/m_k$. The ratio of the conditional variance to $\mu_j^2$ is at most
\[
 \frac{C}{R_k}\sum_{l=k}^j 1/m_l .
\]
Indeed sum the independent descendant variances, using the second moment bound of Section~\ref{sec:quenched} for each initial type at $k$ and $m_{k,l}^h\asymp m_l/m_k$. For $R_k\ge\delta>0$ and $\min_{k\le l\le j}L_l\ge\eta\sqrt n$ the ratio is exponentially small up to a polynomial. A union bound over $j$ keeps $N_j/\mu_j$ between $1/2$ and $2$ there with probability tending to one. By the convergence through the observation time we may confine $R_k$ to a fixed compact subset of $(0,\infty)$ at arbitrarily small cost.

For precision, on a subsequence couple the scaled unabsorbed paths to converge locally uniformly, and pass to a further subsequence on which the preceding high-probability bounds hold eventually for every positive rational $\eta$ and every fixed integer time horizon, with $R_k$ converging to a positive finite limit. Then on each compact interval from $s$ strictly before the first subsequent zero the population paths follow $b$. Almost surely the Brownian path started at its positive endpoint takes a strictly negative value arbitrarily soon after the first zero when finite, by the strong Markov property and immediate oscillation. Thus extinction occurs by any later time, and cannot occur strictly earlier in the limit. The upper bound on $\log(1+N_j)$ by $\max(L_j,0)+\eta\sqrt n+\log 2$ controls the vanishing neighborhood of that zero by continuity. When there is no zero the same compact-interval argument applies on every finite horizon. This proves Proposition~\ref{pr:tree} by the subsequence principle. Consistency also follows by restriction, since later deterministic finite times have no lifetime atom.

Differentiation of \eqref{eq:mass} gives the finite-lifetime density $\tfrac12 s^{-3/2}e^{-\lambda^2s/2}$ per unit $c_i$. The limiting mass at infinity per unit $c_i$ is $\sqrt{2\pi}\lambda_+$ by sending $s\to\infty$. Convergence with a compactified lifetime alone does not establish convergence of this atom.

\subsection{Ultimate survival and the process that escapes}
For $a>0$ tending to zero, take $n=\lfloor(D\sigma/a)^2\rfloor$ at fixed $D\ge1$. By the convergence through the observation time,
\[
 \mathbb P_{r,i}(\tau>n)/a\ \longrightarrow\ c_i F(D)/(D\sigma).
\]
Conditional on $\tau>n$, the upper limit of the probability $L_n<an/2$ tends to zero as $D\to\infty$, by the tilted Rayleigh density. By the convergence through the observation time, $R_n$ can be bounded below by $\delta>0$ with arbitrarily high probability in these successive limits because its limiting law does not depend on $D$. Conditional on any prefix, except with probability $C e^{-cD}$ the fresh centered word after $n$ satisfies
\[
 S_t\circ T^n\ge -a(n+t)/4\qquad(t\ge0).
\]
Indeed apply \eqref{eq:qb} and \eqref{eq:max} on $[0,n]$ and then $[2^j n,2^{j+1}n]$, summing $C\exp(-cD2^{j/2})$. This remains valid with the tree through $n$ observed, since its conditional law uses only the prefix letters. The defect at the cut costs $B$. Outside these exceptions
\[
 L_{n+t}\ge an/4+3at/4-B,\qquad
 \sum_{l\ge n}1/m_l\le C e^{-an/4}/a .
\]
The conditional chance of eventual extinction from the present population is at most
$\exp\{-c R_n/(\sum_{l\ge n}1/m_l)\}$ by the lower bound in \eqref{eq:sandwich} applied to the independent subtrees. This vanishes for each fixed $D,\delta$. Since $F(D)/D\to\sqrt{2\pi}$, taking the successive limits proves \eqref{eq:ultimate}. For $a\le0$ the log mean takes arbitrarily negative values almost surely by \eqref{eq:bar} at zero drift or by the negative drift. In the zero drift case near zero nondegeneracy persists because one fixed word with centered value $>B$ forces unboundedness by repetition. Thus $\inf_j m_j=0$ and survival has probability zero. For each $a>0$, on survival $N_j\to\infty$ almost surely by the positive drift, summability of reciprocal means and Section~\ref{sec:quenched}.

For the law conditioned on eternal survival, \eqref{eq:ultimate} and Proposition~\ref{pr:tree} show that one may impose survival to $Tn$ instead, let $n=\lfloor\sigma^2/a^2\rfloor\to\infty$, and then $T\to\infty$. Indeed the total variation distance of the two conditioned laws is at most $1-\mathbb P(\tau=\infty)/\mathbb P(\tau>Tn)$, which vanishes in those successive limits. By Proposition~\ref{pr:tree} the limiting path is the drift-$1$ excursion measure restricted to infinite lifetime and normalized. Its restriction through $s$ weights the entrance measure at $s$ by $1-e^{-2x}$ at endpoint $x$, by Brownian hitting probabilities. From \eqref{eq:bessel}, at duration $s$ the entrance density per unit $c_i$ relative to the radius $R$ of three-dimensional Brownian motion started at zero is $\sqrt{\pi/2}\,e^{R_s-s/2}/R_s$. Multiplying by $1-e^{-2R_s}$ and dividing by the infinite mass coefficient $\sqrt{2\pi}$ gives exactly $e^{-s/2}\sinh(R_s)/R_s$. Independence of the early limiting law follows from Proposition~\ref{pr:tree}. 

\subsection{Large widths and total progeny}
First prove the width assertion for a threshold $e^{b\sigma\sqrt n}$, $b>0$, in the regime of \eqref{eq:finite}. There are two cutoffs to justify.

\paragraph{Very early hits.} For $0<s<1$,
\begin{equation}\label{eq:early}
 \limsup_n\sqrt n\,\mathbb P_{r,i}
   \{\max_{j\le sn}N_j>e^{b\sigma\sqrt n}\}\le C_b\sqrt s . 
\end{equation}
The chance of a hit while $L_j<b\sigma\sqrt n/2$ is negligible by first moments and a union bound. Cover $1\le j\le sn$ by dyadic intervals $[h,2h]$. A hit there requires $\tau>h$. The quenched probability of the latter is at most $\min_{j\le h}m_j$. Group the depth $-\min_{j\le h}L_j$ into unit bands $[z,z+1)$, $z\ge0$ integer. On these use weight $e^{-z}$ and the barrier $A_h^a(z+1)$. \eqref{eq:moment} gives
\[
 \E_r[\1_{A_h^a(z+1)}\max_{j\le 2h}|L_j|^2]\le C(2+z)\sqrt h .
\]
This yields at most $C_b\sqrt h/n$ per block after summation over $z$. Summing over $h$ proves \eqref{eq:early}.

\paragraph{Late hits.} A first hit after $Tn$, $T>1$, requires survival to $\lfloor Tn\rfloor$ and no hit there. By \eqref{eq:entrance} its scaled upper limit is at most
\begin{equation}\label{eq:latehit}
 c_i\int_0^b xT^{-3/2}e^{-(x-\lambda T)^2/(2T)}dx\le c_i b^2/(2T^{3/2}). 
\end{equation}
The same bound handles survival that long with all previous generations below the threshold. These bounds suffice for all finite $\lambda$, including positive drift.

Consequently the scaled crossing mass is computed by Proposition~\ref{pr:tree}, first restricting to survival to $s$ and testing the maximum over $[s,T]$, then $T\to\infty$ and $s\downarrow0$. The passage on a bounded interval has no boundary mass since the endpoint has a density and the Brownian continuation crosses a hit level immediately unless first hit exactly at $T$, also null. Starting at $x\in(0,b)$ the limiting probability to reach $b$ before zero is
\[
 h_b(x)=\frac{1-e^{-2\lambda x}}{1-e^{-2\lambda b}},
\]
with $x/b$ at zero drift, by the stopped exponential or linear martingale. Set $h_b=1$ for $x\ge b$. Integrating against \eqref{eq:entrance} and putting $x=z\sqrt s$, we get as $s\downarrow0$
\begin{equation}\label{eq:hit}
 \lim_n\sqrt n\,\mathbb P_{r,i}(H_*>e^{b\sigma\sqrt n})
   =c_i h'_b(0)\int_0^\infty z^2e^{-z^2/2}dz
   =c_i\sqrt{\pi/2}\,\frac{2\lambda}{1-e^{-2\lambda b}}. 
\end{equation}
Dominated convergence follows from $h_b(x)\le Cx$ and a Gaussian bound. The zero-drift quotient is $1/b$.

For total progeny use $V_*\ge H_*$. If $H_*\le e^{(b-\epsilon)\sigma\sqrt n}$ with $0<\epsilon<b$, a total above $e^{b\sigma\sqrt n}$ requires $\tau>Tn$ for each fixed $T$ and all sufficiently large $n$, since $Tn+1<e^{\epsilon\sigma\sqrt n}$. Bound this event by \eqref{eq:latehit}, then let $T\to\infty$ and $\epsilon\downarrow0$. This gives the same limit. Taking $n=\lfloor(\log R_0/\sigma)^2\rfloor$ and squeezing $b$ around one proves \eqref{eq:width}. By \eqref{eq:ultimate} and divergence of population on eternal survival, the infinite trees contribute $2u_+$ in units of $c_i\sigma\sqrt{\pi/2}$. Subtracting gives the finite-tree formula and completes Theorem~\ref{th:pop}.

\section{The free chain and the two pinned chains}\label{sec:spin}
Return to the notation of \eqref{eq:ham}. We first work on a deterministic sample. Write $A$ for the bidiagonal matrix, $P=A^{-1}$ and
\[
 p_*=\frac{e^{S_n}}{h_n},\qquad l_i=e^{-S_i},\qquad r_j=\frac{h_n}{h_j}e^{S_j-S_n},\qquad
 P_{ji}=\1_{\{i\le j\}}p_*l_i r_j .
\]
The inverse formula follows by substitution. Use Euclidean and induced operator norms. At $k=\lfloor n/2\rfloor$ put $L_*=\norm{l_{0:k}}^{-1}$ and $R_*=\norm{r_{k:n}}^{-1}$, including $k$ in both ranges.

\begin{lemma}[End formulas and a uniform bound]\label{le:fermion}
We have $L=1/\norm l$, $R=1/\norm r$. With $t_j=\tanh(\beta s_j)$ and $t_j=1$ at zero temperature,
\begin{equation}\label{eq:rectangle}
 0<p_*s_1\prod_{j\ge2}\frac{t_j}{1+s_1/s_j}
 \le C_\beta\le p_*s_1\prod_{j\ge2}t_j\le L_*R_* .
\end{equation}
Also $LR\le p_*s_1$. 
\end{lemma}

\begin{proof}
We spell out the boundary and parity conventions of the free-fermion solution \cite{IR,Young}. Put $\eta_i=(\prod_{k<i}Z_k)X_i$, $\zeta_i=(\prod_{k<i}Z_k)Y_i$. They are Majoranas with $H=\mathrm i\,\eta^T A \zeta$. With $A=U\operatorname{diag}(s_j)V^T$ the new Majoranas $\eta'=U^T\eta$, $\zeta'=V^T\zeta$ give commuting mode parities $P_j=-\mathrm i\,\eta'_j\zeta'_j$ and $H=-\sum_j s_j P_j$. Each sign pattern is simple since a single Majorana toggles just its own mode and the dimension is $2^{n+1}$. The positive singular values are distinct since $A^TA$ is irreducible tridiagonal. Total parity $\prod_i Z_i=(\det U\det V)\prod_j P_j$ follows by grouping the two sets of Majoranas. Here $\det A>0$, so the free ground state is even. Toggling one or two signs gives the energies in Section~\ref{sec:main}.

With $h_n=0$, the two unpaired Majoranas are $\eta^Tl/\norm l$ and $\zeta_n$, by the null equations. Project $X_0=\eta_0$ onto the resulting ground doublet. Nonzero modes change their occupation and disappear under this projection, leaving the unpaired mode with coefficient $1/\norm l$. The projected operator commutes with $X_n$, which exchanges the two parity states. Thus the expectation at $X_n=+1$ has magnitude $1/\norm l$. Its sign is positive. In that sector the $Z$ basis on the first $n$ sites has nonpositive off-diagonal Hamiltonian entries, with connected graph since adjacent pair flips and the last single flip generate all flips. The positive ground vector has strictly positive expectation of the permutation $X_0$. Reflection gives $R$, including its field correction.

The identity $X_0 X_n=(\prod_i Z_i)(-\mathrm i\,\eta_0\zeta_n)$ gives
\[
 C_\beta=\sum_j U_{0j} V_{nj}\prod_{i\ne j}t_i.
\]
Indeed distinct-mode terms have zero diagonal and a repeated parity squares to one. The missing factor $t_j$ is essential. For $j=1$ the softest excitation need not be frozen for this term to persist. For $w\ge0$ the tridiagonal cofactor gives
\[
 \sum_j U_{0j}V_{nj}\frac{s_j}{s_j^2+w^2}
 =[A(A^TA+w^2 I)^{-1}]_{0n}
 =p_*\prod_j(1+w^2/s_j^2)^{-1}.
\]
The numerator is independent of $w$ by the extreme corner minor and the value at zero is $P_{n0}$. For $w_m=\pi m/\beta$ the elementary partial fractions of $\coth$ give $\sum_{m\in\mathbb Z}s^2/(s^2+w_m^2)=\beta s\coth(\beta s)$ (also by the logarithmic derivative of the product for $\sinh$). Therefore
\begin{equation}\label{eq:thermal}
 C_\beta=\frac{p_*}{\beta}\prod_jt_j\sum_{m\in\mathbb Z}\prod_j f_j(w_m),
 \qquad f_j(w)=s_j^2/(s_j^2+w^2).
\end{equation}
Give $m$ probability proportional to $f_1(w_m)$ and write $\langle\cdot\rangle$ for this average. Then $C_\beta/(p_*s_1\prod_{j\ge2}t_j)=\langle\prod_{j\ge2}f_j\rangle\le1$. Since the factors are nonnegative and decreasing in $|w_m|$, this average is at least $\prod_{j\ge2}\langle f_j\rangle$. Indeed two decreasing functions have nonnegative covariance by averaging the product of their differences at two independent draws, and we can iterate. For $a=s_1$, $b=s_j>a$, use $f_1 f_j=(b^2 f_1-a^2 f_j)/(b^2-a^2)$ to get
\[
 \langle f_j\rangle=\frac{b^2-ab\coth(\beta b)/\coth(\beta a)}{b^2-a^2}
 \ge\frac{b}{a+b}.
\]
The inequality uses the decrease of $\coth$. Pass to $\beta=\infty$ by continuity. For $n=1$ there is just one factor in the average, so the lower bound in \eqref{eq:rectangle} is exact at zero temperature. Finally $P$ contains the rectangle $j\ge k\ge i$ of norm $p_* /(L_*R_*)$, while the full outer product bounds its norm by $p_* /(LR)$. Use $\norm P=1/s_1$.
\end{proof}

\subsection{The sample selected by two ends}
An inward walk $T_j$ can be either $S_j$ or $S_n-S_{n-j}$. Its pinned weight through $m$ is
\[
 W_m=\left(\sum_{j=0}^m w_j e^{-2T_j}\right)^{-q/2},
 \qquad w_j=1\ \text{on the left},\qquad w_j=(h_n/h_{n-j})^2\ \text{on the right}.
\]
In both cases $w_0=1$. These weights are nonincreasing in $m$ on the same inward sequence. We claim that if the per-step shift is $\delta$ with $\delta\sqrt{m/v}\to\mu$, then for bounded continuous $H$,
\begin{equation}\label{eq:soft}
 \sqrt m\,\E[W_m H(T_{m\,\cdot}/\sqrt{mv})]
 \longrightarrow A\,\E[H(M)e^{\mu M_1-\mu^2/2}]
\end{equation}
with $A=A_q$ or $B_q$, respectively, and a unit meander. This proves \eqref{eq:ones}.

On the left restrict to the event in Proposition~\ref{pr:entry} for the centered additive word with drift $\delta$. Truncating the sum at $l$ costs $o(1)$ in the successive limits by \eqref{eq:late}, since the negative power is Lipschitz on $[1,\infty)$. The truncated weight converges uniformly to a cylinder function. Outside the barrier the weight is at most the exponential of $-q$ times the depth. Thus \eqref{eq:bar} removes the restriction along admissible levels. In particular $A_q$ equals $\sqrt v/2$ times the integral of the infinite critical weight against the corresponding $W$.

For the right, reverse the stationary source starting with site $n$. If $T'_j$ includes this first letter in its sum of $j$ increments, then $T_j=T'_{j+1}-T'_1$. Use the proposition on $T'$ through $m+1$. The shifted paths differ by $O(1/\sqrt m)$ after rescaling, since steps are bounded. The two exponential sums with the matching lengths are comparable uniformly, including their initial terms, by bounded marks and first step. Late terms satisfy the same comparison with a one-step shift. The same truncation gives $B_q$ as $\sqrt v/2$ times the integral of the marked infinite weight against the reversed half measure. Both constants are finite by the depth bounds and positive by almost sure summability under those nonzero measures.

Write $W_*=(L_*R_*)^q$. In units $b_n$, the two inward paths through the midpoint, under $nW_*\,\mathrm dp$, converge as finite measures to independent half-duration meanders weighted by
\begin{equation}\label{eq:two}
 2 A_q B_q\, e^{\lambda Y-\lambda^2/2}.
\end{equation}
Here the two meanders have yet to satisfy the ceiling test. To prove this, shorten both pieces by $g$ bonds. The left piece uses letters through $k-g-1$ and the right uses letters down to $k+g$. By relative mixing the joint measure differs from the independent product on bounded tests by at most $\psi(2g)$ times the product mass and the test norm. For fixed $g$ the product limit follows from \eqref{eq:soft} with $\mu=\lambda/\sqrt2$. Restoring the paths changes their scaled uniform distance by $O(g/b_n)$. Restoring the weights costs $o(1/n)$ before multiplication by $n$, by monotonicity and \eqref{eq:soft} at lengths differing by $g$. Bound each difference times the opposite shortened weight by cutting the two disjoint sets of letters with \eqref{eq:qb}. Then let $g\to\infty$. Under the normalized $W_*$ law we also have $-\log W_*=o_{\PP}(b_n)$, since the weight below $e^{-\eta b_n}$ contributes at most $O(n e^{-\eta b_n})$.

\subsection{Two rises and a fall}\label{sec:rises}
Let $f$ denote the concatenation before conditioning, $y=f(1)$ and $D_f=\max_{u\le w}(f(u)-f(w))$. On
\[
 G=\{0<f(t)<y\text{ for all }0<t<1\}
\]
the minimum and maximum occur only at the outside endpoints. The complementary event gives a strict undershoot or overshoot almost surely. Indeed the inward meanders are strictly positive away from their starts, and equality of a maximum to the endpoint sum has probability zero by conditioning on its own meander and using the continuous density of the other endpoint. The tilt in \eqref{eq:two} preserves these assertions.

Couple the paths under the normalized $W_*$ law to converge uniformly, also taking $-\log W_*/b_n\to0$ in this coupling. On $G$ the omitted pieces of $l,r$ are exponentially small in norm, by compactness on the respective halves. Hence
\[
 LR\sim L_*R_*,\qquad \norm P\sim p_* /(L_*R_*),\qquad b_n^{-1}\log\norm P\to y .
\]
The nonzero two-row minors of $P$ use columns $i,k'$ and rows $j,l'$ with $i\le j<k'\le l'$. Their values are $P_{ji} P_{l'k'}$. The largest minor controls the norm of $\bigwedge^2P$ up to a polynomial in $n$. Its scaled logarithm tends to $y+D_f$, since the maximum sum of two disjoint rises uses the outer endpoints and a maximizing drop in between. Strictly ordered inner mesh points can approximate any such pair. Therefore
\[
 -\log s_2/b_n\to D_f,\qquad s_1/s_2=\exp[-b_n(y-D_f+o(1))].
\]
Here $D_f<y$ by the order of the unique extrema. On the complement of $G$ the last row or first column gives $p_*s_1\le \min(L,R)$ exponentially small. Since $L_*R_*$ is subexponentially small at worst, the normalized free and pinned quantities vanish there.

On $G$, if $d>D_f$, then $1-\prod_{j\ge2}t_j\le 2n e^{-2\beta s_2}\to0$ and $\sum_{j\ge2}\log(1+s_1/s_j)\le n s_1/s_2\to0$, so \eqref{eq:rectangle} gives $C_\beta/(L_*R_*)\to1$. If $d<D_f$, then $t_2\to0$, giving zero. Thus, except for ties addressed below, the ratios $C_\beta/(L_*R_*)$ and $LR/(L_*R_*)$ converge to $\1_G\1_{\{D_f<d\}}$ and $\1_G$ respectively. Both are bounded by one. At zero temperature this already gives $n\E|C^q-(LR)^q|\to0$ and the path law under $\PP_q$ from \eqref{eq:two}, including both mode limits.

\section{The two-ended Brownian law}\label{sec:draw}
Let $p_t^y(x,z)$ be the variance-one Brownian heat kernel killed outside $(0,y)$ and $j_t(y)=-\partial_x\partial_z p_t^y(0,y)$. At fixed ceiling $y$ the half-duration meander endpoint density with the ceiling imposed is $\partial_x p_{1/2}^y(0,z)/(2/\sqrt\pi)$, since $2/\sqrt\pi$ is the half-line survival derivative. Integrating the product of the two densities at complementary endpoints $z,y-z$ and using reflection and the semigroup property gives
\[
 \Pr(G,Y\in\mathrm dy)=\tfrac\pi4 j_1(y)\dd y
\]
under the untilted meanders. This disintegration at a varying ceiling follows also by first using constant ceilings on small endpoint-sum intervals and squeezing by continuity. With $\phi$ the standard normal density, the image expansion gives
\[
 j_1(y)=4\sum_{k\ge0}\phi''((2k+1)y),\qquad
 \int_\epsilon^\infty j_1(y)\dd y
 =4\epsilon\sum_{k\ge0}\phi((2k+1)\epsilon)\to1.
\]
The series and its integrated version converge absolutely away from zero. Hence $\Pr(G)=\pi/4$ and $Y$ under $\cB$ has density $j_1$. This is the density in the hard ballot calculation of \cite[Eqs.~(25)--(26)]{Ballot}. Combining with \eqref{eq:two} accounts for the factor $\pi/2$.

\begin{proposition}[Thermal and capacity curve]\label{pr:curve}
$D>0$ almost surely and for $d>0$,
\begin{equation}\label{eq:series}
 \Pr(D<d)=1-\frac{4d}{\sqrt{2\pi}}\sum_{k\ge0}
 [1-(-1)^k(2k+1)]\,e^{-(2k+1)^2d^2/2}.
\end{equation}
Thus at $\lambda=0$ this is the fraction of the ground moment retained in \eqref{eq:amplitude}, independent of $q$.
\end{proposition}

\begin{proof}
For comparison, Hu, Shi and Yor \cite{HSY} consider the drawdown of a single meander. Here at duration $T$ the joint measure with endpoint density $j_T(y)$ is $T^{-1}$ times the Brownian scaling of the law of $\cB$, by $j_T(y)=T^{-3/2}j_1(y/\sqrt T)$. At fixed $T,y$ the conditional path is the flat-wall Brownian house-moving bridge \cite[Theorem~3.1 and Corollary~3.1]{House}. It arises from killed bridges from $x$ to $z=y-\eta$ as $x,\eta\downarrow0$. To see the path convergence, split at $T/3,2T/3$. Use independent Brownian paths from $x,\eta$ conditioned to stay positive for the two outer pieces, reflecting and reversing the last one. Weight by the event that both maxima are below $y$ and by
$p_{T/3}^y(M(T/3),y-N(T/3))$ for the two inward paths $M,N$. Join by a killed middle bridge. In the limit the outer pieces before weighting are meanders by \eqref{eq:bessel}. The kernel is bounded and continuous up to the walls. Meander maxima have no atoms by the integrated ceiling kernel. Interior killed bridges vary continuously by conditioning ordinary Gaussian bridges, since boundary touching without crossing has probability zero. This proves weak convergence on paths. Splitting instead at the midpoint identifies the limit by the preceding two-entrance disintegration. In particular there is an interior Brownian bridge piece, so the path is almost surely nonmonotone and $D>0$.

At fixed $y,d>0$ let $D_T$ denote the drawdown of this duration-$T$ bridge. For $\kappa=\sqrt{2s}$, $s>0$,
\begin{equation}\label{eq:bond}
 \int_0^\infty e^{-sT}j_T(y)\Pr(D_T<d\mid y)\dd T
 =\frac{2\kappa}{\sinh(\kappa(d\wedge y))}
   e^{-\kappa\coth(\kappa d)(y-d)_+}.
\end{equation}
Both branches occur in Kantha, Monthus and Laflorencie \cite[Eqs.~(39)--(40)]{KML}. Set their rise $V_1''=y$, threshold $\Gamma=d$ and Laplace parameter $p_1''=2s$, and multiply by two for our time convention. Their second branch uses $0<V_1'<y<d$ and is independent of $V_1'$. The expressions agree at $y=d$ by continuity. For $y\ge d$ this is the zero-drift ascending-bond transform of Monthus \cite[Eq.~(125)]{Monthus}, also \cite[Eq.~(F.10)]{MonthusRG}. We verify the normalization and the bridge interpretation.

The unrestricted Dirichlet resolvent for $0<x<z<y$ is
\[
 G_s^{(0,y)}(x,z)=\frac{2\sinh(\kappa x)\sinh(\kappa(y-z))}{\kappa\sinh(\kappa y)}
\]
by the elementary Green function equation. After dividing the kernel by $x\eta$ the convergence to $j_T(y)$ is also in $L^1(e^{-sT}\mathrm dT)$. Indeed the integrals converge to $2\kappa/\sinh(\kappa y)$, the transform of $j_T(y)$ by differentiation at opposite walls. The derivatives are integrable there by short-time Gaussian bounds from images and the long-time sine series. Nonnegative densities with convergent integrals give the asserted $L^1$ convergence. Hence the corresponding integrated path measures converge weakly, rescaling the time domain to $[0,1]$ without changing heights.

Up to first hitting $z$ from $x<d\wedge z$, stay above the larger of zero and the running maximum minus $d$. The discounted hitting probability is
\[
 \frac{\sinh(\kappa x)}{\sinh(\kappa(d\wedge z))}
 \exp[-\kappa\coth(\kappa d)(z-d)_+].
\]
Use interval exit up to $d\wedge z$. If $z>d$, partition $[d,z]$ in equal steps $h<d$. On each step the two endpoint barriers bound the discounted factor between $\sinh(\kappa(d-h))/\sinh(\kappa d)$ and $\sinh(\kappa d)/\sinh(\kappa(d+h))$. Multiply by the strong Markov property and send $h\to0$.

Write $\rho$ for the first hit of $z$ and $H_s$ for the discounted hitting probability just computed. For $\eta<d$ let $I=((y-d)_+,y)$. After $\rho$, staying in $I$ suffices for the drawdown constraint, while staying in $(0,y)$ is necessary. Thus the integrated constrained kernel before division by $x\eta$ lies between
\[
 H_s G_s^{I}(z,z)\quad\text{and}\quad H_s G_s^{(0,y)}(z,z).
\]
Indeed the bridge from $x$ to $z$ hits $z$ strictly before $T$ almost surely by immediate oscillation in reverse. Stop first on $\rho\le T-\epsilon$. For either post-hit interval $J$, the density of the continuation ending at $z$ is $p_{T-\rho}^J(z,z)$ by the Markov property. This holds pointwise for the bridge by its transition-density formula up to $T-\epsilon$ and the strong Markov property. Let $\epsilon\downarrow0$ and integrate over $T$ by Tonelli to obtain the products above. Both resolvent factors are asymptotic to $2\eta$. After division by $x\eta$ the common limit is continuous in $d$, so squeezing with $d\pm\epsilon$ in the integrated weak convergence proves \eqref{eq:bond} and excludes atoms in that integrated measure.

Subtract from the unrestricted transform, then integrate over $y>d$, retaining nonnegative mass. With $D$ at time one,
\begin{align*}
 \int_0^\infty e^{-sT}\Pr(D\ge d/\sqrt T)\frac{\mathrm dT}{T}
 &=2[\log\coth(\kappa d/2)-\sech(\kappa d)]\\
 &=4\sum_{k\ge0}\left(\frac1{2k+1}-(-1)^k\right)e^{-(2k+1)\kappa d}.
\end{align*}
Invert $e^{-a\sqrt{2s}}$ by the first-hit density $a e^{-a^2/(2T)}/\sqrt{2\pi T^3}$. Absolute integrability term by term against $e^{-sT}$ follows by geometric decay. The series gives the tail almost everywhere in $T$, hence everywhere by monotonicity and continuity of the series on compact positive intervals. This proves \eqref{eq:series}.
\end{proof}

In particular the threshold has no atom also under the absolutely continuous drift tilt. This completes \eqref{eq:amplitude}. Figure~\ref{fig:curves} compares the normalized one- and two-ended crossovers.

\begin{figure}[!ht]
\centering\input{figures/curves-data.tex}
\begin{tikzpicture}[font=\small,>=Stealth,line cap=round,line join=round]
\begin{scope}[x=1.94cm,y=.84cm]
\node[font=\bfseries\small,text=ink] at (0,4.67) {One direction};
\foreach \y in {1,2,3,4}{
 \draw[black!14] (-1.5,\y)--(1.5,\y);
 \node[left,black!70] at (-1.5,\y){\y};
}
\draw[->,black!60] (-1.5,0)--(1.67,0);
\draw[->,black!60] (-1.5,0)--(-1.5,4.23);
\foreach \x in {-1.5,-1,-0.5,0,0.5,1,1.5}{
\draw[black!50] (\x,0)--(\x,-.07) node[below,black!75]{\x};}
\draw[black!18] (0,0)--(0,4.05);
\draw[ink,line width=1.55pt] plot coordinates {\SurvivalPoints};
\draw[rust,dashed,line width=1.1pt] (-1.5,0)--(0,0)--(1.5,3.75994);
\fill[ink] (0,1) circle (1.6pt);
\node[text=ink] at (-.55,2.45) {$F(\lambda)$};
\draw[ink,->] (-.35,2.32)--(.19,1.35);
\node[text=rust] at (.97,1.03) {$\sqrt{2\pi}\lambda_+$};
\draw[rust,->] (.96,1.27)--(.75,1.80);
\node at (0,-.97){Scaled drift $\lambda$};
\end{scope}
\begin{scope}[shift={(5.26cm,0)},x=3.88cm,y=3.36cm]
\node[font=\bfseries\small,text=ink] at (.75,1.1675) {Two ends};
\foreach \y in {0.25,0.5,0.75,1}{
 \draw[black!14] (0,\y)--(1.5,\y);
 \node[left,black!70] at (0,\y){\y};
}
\draw[->,black!60] (0,0)--(1.59,0);
\draw[->,black!60] (0,0)--(0,1.06);
\foreach \x in {0,0.3,0.6,0.9,1.2,1.5}
 \draw[black!50] (\x,0)--(\x,-.0175) node[below,black!75]{\x};
\draw[aqua,line width=1.55pt] plot coordinates {\RetainedPoints};
\draw[aqua,densely dashed] (.7,0)--(.7,.517103);
\fill[aqua] (.7,.517103) circle(1.75pt);
\node[text=aqua,fill=white,inner sep=1.3pt] at (1.12,.43) {$d=0.7$};
\node[text=aqua] at (1.12,.30) {$51.7\%$};
\node at (.75,-.2425){Scaled threshold $d$};
\end{scope}
\end{tikzpicture}
\caption{Left, the finite-survival multiplier $F$ and the ultimate-survival contribution $\sqrt{2\pi}\lambda_+$ in the same units. The vertical difference is survival to the observation time followed by extinction. Right, the critical fraction of a free moment retained at scaled log inverse temperature $d$, also the fraction for the matched cap. Curves are evaluations of \eqref{eq:finite}, \eqref{eq:ultimate} and \eqref{eq:series}.}
\label{fig:curves}
\end{figure}

The unrestricted transform also makes the comparison to Fisher and Young \cite[Eq.~(86)]{FY} explicit. For independent log fields and bonds, take their length units $T=nv/2$ and drift parameter $\delta=-\E\log(J_i/h_i)/v$ \cite[Eqs.~(5)--(6)]{FY}. Then $\lambda=-\delta\sqrt{2T}$. Set $\Gamma=\sqrt2\,y$. At fixed positive $\Gamma$ the transform in $T$ of
$e^{-\delta\Gamma-\delta^2 T}j_T(\Gamma/\sqrt2)\mathrm d\Gamma/\sqrt2$
is $2\sqrt{s+\delta^2}\,e^{-\delta\Gamma}\mathrm d\Gamma/\sinh(\Gamma\sqrt{s+\delta^2})$. This is their integrand up to an overall coefficient. A positive height cutoff is needed before integration in this representation. The one-end expression of Monthus \cite[Eq.~(63)]{Monthus} has the factor $F(\lambda)$ at $\gamma=\sqrt2\,\lambda$.

\section{Capacity on a single sample}\label{sec:cap}
In either direction let $e^{2T_j}$ be the cumulative offspring mean, $T_0=0$. Thus
\[
 T_j=S_j\quad\text{or}\quad
 T_j=S_n-S_{n-j}+\log(h_{n-j}/h_n).
\]
Put $\Delta_T=\max_{j\le k}(T_j-T_k)$ and $Z_T=\sum_{0\le j\le k\le n} e^{2(T_j-T_k)}$. In both directions $\Delta_T=\Delta+O(1)$ and $Z_T\asymp Z_S$ because the field corrections are bounded. Write $Q(K)$ for the conditional survival probability in the chosen direction.

\subsection{One cut and repeated cuts}
For a geometric law of mean $m$ the generating function $f(s)=1/[1+m(1-s)]$ has $1/(1-f(s))=1+1/[m(1-s)]$. Write
\[
 A_j'=\sum_{i\le j}e^{2(T_j-T_i)},\qquad
 B_j'=\sum_{k\ge j}e^{2(T_j-T_k)},\qquad
 r_j'=(1-1/A_j')(1-1/B_j').
\]
Composing the reciprocal identity backwards gives single-particle uncapped survival $u_j=1/B_j'$ from generation $j$. In particular $U(\infty)=(LR)^2$. For the uncapped count $N_j$ from one at zero,
\[
 \frac1{1-\E_x s^{N_j}}=\sum_{i<j}e^{-2T_i}+\frac{e^{-2T_j}}{1-s}.
\]
Thus $N_j$ conditional on being positive is geometric on the positive integers with mean $A_j'$.

Imposing a cap at $j$ alone loses exactly the fraction $(r_j')^K$ of uncapped survival. Indeed, if the incoming count is $z>K$, the lost success probability is $t^K(1-t^{z-K})$ with $t=1-u_j$. Given $N_j>K$ the excess has the positive conditional geometric law again. The conditional probability of exceeding $K$ given positivity is $(1-1/A_j')^K$, and the remaining success expectation cancels in the relative loss. This includes zero loss at the last step. For repeated caps,
\begin{equation}\label{eq:single}
 \max_{1\le j\le n}(r_j')^K\le 1-Q(K)/Q(\infty)
 \le\sum_{j=1}^n(r_j')^K .
\end{equation}
Couple nested populations by sharing the reproduction of shared particles. A single cap can only give greater survival than all caps. For the other bound insert caps chronologically with the future still uncapped. The incoming count is stochastically dominated by the uncapped count and the loss function is nondecreasing in that count. Sum the absolute one-cut losses. The same bounds with maximum and sum over both capped directions follow by multiplication for $U$.

Let $b$ be the maximum, over the capped directions and $0\le j\le n$, of
\[
 T_j-\max\left(\min_{i\le j}T_i,\ \min_{k\ge j}T_k\right).
\]
Then at a maximizing site $\min(A_j',B_j')\ge e^{2b}$ and everywhere $\min(A_j',B_j')\le(n+1)e^{2b}$. Thus
\[
 \theta e^{2b}/2\le K_\theta\le
 \left\lceil(n+1)e^{2b}\log\frac{2n}{1-\theta}\right\rceil .
\]
Indeed $1-(r_j')^K\le2Ke^{-2b}$ at the peak, while every loss term is at most $\exp[-K e^{-2b}/(n+1)]$. If $b=0$ the lower bound is automatic. For the right panel of Figure~\ref{fig:drop}, take $h_i=1$, $n=2m$ and $m$ unit rises followed by $m$ unit falls, an allowed sample of fair independent signs. With the forward cap $b=m$. No two disjoint rises have sum greater than $m$, so $\norm{\bigwedge^2P}\le(n+1)^2e^m$ and $\norm P\ge e^m$. Hence $1/s_2\le(n+1)^2$. A uniform comparison as in \eqref{eq:tight} would fail.

\subsection{The common crossover}
Two simpler bounds will suffice for a tight logarithmic error. For each finite cap,
\begin{equation}\label{eq:cap}
 Q(K)\le K e^{-2\Delta_T},\qquad
 0\le 1-Q(K)/Q(\infty)\le \sum_{j=1}^n e^{-Ku_j}\le Z_T/K .
\end{equation}
The first counts expected descendants across a maximizing interval starting with at most $K$ particles. The other bounds follow from \eqref{eq:single} and $e^{-x}\le 1/x$.

Return to the law proportional to $W_*$. Both observables in \eqref{eq:joint} divided by $W_*$ lie in $[0,1]$. On $G$ we have $U(\infty)=\exp[-o(b_n)]$ in the path coupling. If $D_f<d$, both losses vanish by $Z_T\le(n+1)^2e^{2\Delta_T}$ and \eqref{eq:cap}. If $D_f>d$, the smaller cap forces exponentially small survival by the first bound. Off $G$ even the uncapped ratio tends to zero. Thus the two normalized quantities have the same limit almost surely, and bounded convergence with \eqref{eq:two} proves \eqref{eq:joint}.

The deterministic qualification in \eqref{eq:joint} matters. At zero temperature, take both caps equal to one if $n$ is a power of two and $C>\epsilon$, and infinite otherwise. Since $\PP(C>\epsilon)=O_\epsilon(1/n)$, almost surely the caps are eventually infinite on a common infinite sample. Yet for sufficiently small fixed $\epsilon>0$,
\[
 \liminf_n n\E[C^q\1_{\{C>\epsilon\}}]>0,
 \qquad
 \E[C^q\1_{\{C\le\epsilon\}}]\le\epsilon^{q/2}\E C^{q/2}
\]
by the ground moments at both orders. With cap one each step succeeds with probability $m/(1+m)$ for offspring mean $m$, uniformly bounded away from one. Thus \eqref{eq:joint} fails along the powers of two. The same example works with $\beta=e^n$, since comparison with $(LR)^q$ at both temperatures gives $n\E|C_\beta^q-C^q|\to0$.

\subsection{Tight multiplicative factors}
For a drop from $i$ to $j$, $i<j$, the minors of Section~\ref{sec:rises} with these inner indices form a block of $\bigwedge^2 P$. With outer indices $u\le i$ and $w\ge j$ its entries are
\[
 P_{iu}P_{wj}=\frac{e^{S_i-S_j}}{h_i}P_{wu}.
\]
The rectangle $P_{j:n,0:i}$ has rank one, so its Frobenius and operator norms coincide. Its norm is between $p_*$ and $\norm P$. All nonzero minors occur once in these blocks. Thus for $\Delta>0$ and any maximizing pair $(i_*,j_*)$,
\[
 (LR)^2\frac{e^{2\Delta}}{h_{i_*}^2}
 \le \frac1{s_2^2}
 \le \sum_{i<j}\frac{e^{2(S_i-S_j)}}{h_i^2}
             \frac{\norm{P_{j:n,0:i}}^2}{\norm P^2}
 \le \frac{Z_S}{(\min_i h_i)^2}.
\]
Indeed $1/s_2=\norm{\bigwedge^2 P}/\norm P$. Use the maximizing block and $p_*/\norm P\ge LR$ for the lower bound and sum squares for the upper bounds, which hold also at $\Delta=0$.

Likewise \eqref{eq:cap} bounds $K_\theta$ below by $c\theta U(\infty)e^{2\Delta}$ and above by $\lceil C_1 Z_S/(1-\theta)\rceil$ with a fixed $C_1$ for either or both directions capped. Under $\PP_q$, $(LR)^{-1}$ is tight. Indeed $n\E|C^q-(LR)^q|\to0$ and $n\E(LR)^{q/2}=O(1)$, so the weighted probability of $LR<\epsilon$ is at most $O(\epsilon^{q/2})+o(1)$. Since $\Delta/b_n$ converges to the tilted $D>0$, it remains to prove
\begin{equation}\label{eq:occupation}
 Z_S e^{-2\Delta}=O_{\PP_q}(1).
\end{equation}

Fix $0<\epsilon<1/3$ and consider $i,j$ with $i,j-i,n-j\ge\epsilon n$. Put $m=\lfloor\epsilon n/4\rfloor$. If $S_i-S_j\ge\Delta-h$, $h\ge0$, then $S_i$ is within $h$ of the maximum on $[i-m,i+m]$ and $S_j$ within $h$ of the minimum on $[j-m,j+m]$, by varying one index at a time. Thus $S_i-S_{i\pm r}\ge-h$ and $S_{j\pm r}-S_j\ge-h$ for $0\le r\le m$. These are four barrier tests on disjoint $m$-step blocks. Each test costs at most $C_\epsilon(1+h)/\sqrt n$ by \eqref{eq:bar}, with reversal and sign chosen accordingly.

By \eqref{eq:rectangle}, $C^q\le(\norm{l_{0:m}}\norm{r_{n-m:n}})^{-q}$. The two outer weights use letters disjoint from the four blocks and each has expectation $O_\epsilon(n^{-1/2})$ by \eqref{eq:soft}. Cutting these six pieces with \eqref{eq:qb} therefore gives
\[
 \E[C^q\1_{\{S_i-S_j\ge\Delta-h\}}]\le C_\epsilon(1+h)^4 n^{-3}.
\]
Sum over pairs and divide by $\E C^q\asymp 1/n$. The expected number of such pairs under $\PP_q$ is at most $C_\epsilon(1+h)^4$. Summing over unit bands of $\Delta-(S_i-S_j)$ with exponential discount bounds the expectation of this part of \eqref{eq:occupation} uniformly in $n$.

Every maximizing pair of $\cB$ lies strictly inside $0<u<w<1$, since $D>0$ and the unique extrema are at the ends. Thus for arbitrarily high probability we can choose deterministic $\epsilon,\eta>0$ so the maximum drop on $\min(u,w-u,1-w)\le\epsilon$ is below $D-2\eta$. Indeed the closed sets decrease to the boundary, where the maximum drop is zero. Uniform path convergence in law transfers this gap with $\eta$ in place of $2\eta$. The remaining pairs then contribute at most $(n+1)^2 e^{-2\eta b_n}$. This proves \eqref{eq:occupation} and hence \eqref{eq:tight}, completing Theorem~\ref{th:spin}.

\subsection{Changing the offspring law}
Keep \eqref{eq:means} and the deterministic thresholds of Theorem~\ref{th:spin}. Allow other conditionally independent one-type offspring laws, identical within each generation and direction, with uniformly bounded second moments and uniformly positive probabilities of two or more children. Then \eqref{eq:tight} still holds, and with $\mathcal H=U(\infty)/(LR)^2$,
\begin{equation}\label{eq:other}
 n\,\E\big|U(K_+,K_-)^{q/2}-\mathcal H^{q/2} C_\beta^q\big|\to0.
\end{equation}
Indeed $u_j\asymp1/B_j'$ by \eqref{eq:sandwich}, which was deterministic, so $\mathcal H$ is bounded above and below by positive constants. At each chronological insertion the conditional loss $t^K(1-t^{z-K})$ for $z>K$ is at most $t^K(1-t^z)$, a fraction of the pre-cut success probability. Summing proves \eqref{eq:cap} with a constant in the last bound. Thus \eqref{eq:occupation} and the bounds on $K_\theta$ still give \eqref{eq:tight}. On dividing by $\mathcal H^{q/2}W_*$ the two normalized terms of \eqref{eq:other} have the same indicator limit and are bounded by one. Boundedness of $\mathcal H$ permits restoring the factor after averaging.

A deterministic replacement for $\mathcal H$ need not work. Take independent fair marks $\gamma_i\in\{1,2\}$ independent of the chain, and forward generating functions $1-m_i(1-s)/(1+\gamma_i m_i(1-s))$ for the forward means $m_i$. These are mixtures of zero and a geometric law of mean $\gamma_i m_i$ with the latter chosen with probability $1/\gamma_i$. Keep reverse reproduction geometric. Then
\[
 1/Q_+(\infty)=\sum_{i<n}\gamma_i e^{-2S_i}+e^{-2S_n}.
\]
Changing $\gamma_0$ changes $\mathcal H$ by at least $L^2/4$, since both reciprocals are at most $2/L^2$. Under $\PP_q$ the marks remain independent and $1/L$ is tight. Thus $\mathcal H^{q/2}$ cannot concentrate at a scalar, already with infinite caps and zero temperature.

\appendix
\section{A microscopic coefficient for uniform disorder}\label{sec:box}
Suppose all bonds and fields are independent uniform variables on $(0,1)$, with no shift. This is the critical box model of \cite{FY,DY}. Its unbounded log increments call for a separate argument. We prove \eqref{eq:ones} and \eqref{eq:amplitude} at $\lambda=0$, with $v=2$, $A_q=B_q$, and
\begin{equation}\label{eq:box}
 K_{\rm box}=\lim_{n\to\infty} n\,\E C=\frac{2}{f(\infty)^2},
 \qquad 1.0500589994\le K_{\rm box}\le1.0500590368 .
\end{equation}
This fixes the amplitude left open by the scaling argument in \cite[Eq.~(87)]{FY}. Counting sites in place of bonds has no effect on this limit.

\subsection{A scalar equation}
Set $g(s)=\tfrac12\log(1+e^{2s})$, $u(s)=\tfrac12\log(e^{2s}-1)$ for $s>0$. Define
\[
 f(s)=e^s\quad(s\le0),\qquad
 f'(s)=\int_{u(s)}^s f(r)\dd r\quad(s>0).
\]
The interval length $b(s)=s-u(s)=-\frac12\log(1-e^{-2s})$ is integrable on $(0,\infty)$ with integral $\pi^2/24$ by expansion. Successive integral iteration converges on compact intervals by the factorial bounds from iterating $\int_0^s b(r)\dd r$, giving the unique positive increasing continuous solution. Gronwall gives $1<f(\infty)\le e^{\pi^2/24}<2$.

For each end separately the increments, including the right field correction by using $\log(J_i/h_{i+1})$ in reverse, are independent Laplace with density $e^{-|x|}/2$. Reversing the order in the one-end sum shows that $-\log L$ has the law of $T_n$ given by $T_0=0$, $T_{m+1}=g(T_m+X_{m+1})$ with independent Laplace variables. Compare the recursion in \cite[Eq.~(6)]{DY}. For $0<z<1$ let $\delta=1-z$, $\Pr(G=j)=\delta z^j$, independently, and let $f_z$ be the density of $T_G+X$ with fresh $X$. It is the convolution of the Laplace density with $\delta\delta_0+z\operatorname{Law}(g(T_G+X))$. Thus $f_z(s)=c_z e^s$ on $s\le0$ with $2c_z=\E e^{-T_G}$. Apply $1-\partial_s^2$ in distributions and integrate from $-\infty$ to $s>0$ to get
\[
 f_z'(s)=\int_{u(s)}^s f_z(r)\dd r-\delta\left(1-\int_{-\infty}^{u(s)} f_z(r)\dd r\right).
\]
By positive iteration on the difference and Gronwall,
$0\le c_z f(s)-f_z(s)\le \delta s e^{\pi^2/24}$ for $s\ge0$.

Now $\sqrt\delta\,T_G$ converges to an exponential variable of rate one. Indeed at length $n$ the log sum differs from the maximum of the negative partial sums by at most $\tfrac12\log(n+1)$. Use the invariance principle with variance two and $\delta G\Rightarrow\operatorname{Exp}(1)$. The Brownian maximum to this independent exponential time has the asserted law by the hitting-time transform. Adding the fresh $X$ does not change the limit. Integrating the comparison over $[0,a/\sqrt\delta]$ gives
\[
 \frac{c_z}{\sqrt\delta}[a f(\infty)+o(1)]
 =1-e^{-a}+o(1)+O(a^2).
\]
Send $z\uparrow1$, then $a\downarrow0$, to get $c_z/\sqrt\delta\to1/f(\infty)$. By dominated convergence,
\[
 \E e^{-qT_G}=\delta+z\int_{\R} e^{-qg(s)}f_z(s)\dd s
 \sim \frac{\sqrt\delta}{f(\infty)}\int_{\R} e^{-qg(s)} f(s)\dd s .
\]
The deterministic-length expectations decrease by the original partial-sum representation. The power-series Tauberian and monotone density theorems \cite[\S1.7]{BGT} give
\[
 A_q=\frac1{\sqrt\pi f(\infty)}\int_{\R}e^{-qg(s)}f(s)\dd s,\qquad
 A_1=\frac{2}{\sqrt\pi f(\infty)}
\]
where the latter also follows directly from $2c_z$.

\subsection{The path under the one-end weight}
We justify the meander limit independently of the finite-alphabet argument. In the unmarked Laplace walk write $W_j=(\sum_{l=0}^j e^{-2S_l})^{-q/2}$. Under density $W_m/\E W_m$ the maximum absolute displacement through $r\le m$, divided by $\sqrt m$, has $L^4$ norm $O((r/m)^{3/8})$. Indeed on $[h,2h]$ use $W_m\le W_h$, independence and Doob's inequality to bound the unscaled fourth moment of the displacement from $h$ by $C\sqrt{m/h}\,h^2$. Sum fourth roots on dyadic blocks, including the first step. Away from zero, tightness follows by domination with the weight at a fixed positive fraction of $m$ and ordinary functional tightness for the remaining increments. Limits are nonnegative since negative depth of order $\sqrt m$ costs exponentially small weight.

Fix $\epsilon>0$, $r=\lfloor\epsilon m\rfloor$. Under the normalized prefix weight $W_r$, the remaining increments converge to independent Brownian motion in units $\sqrt{2m}$. Take a subsequential prefix limit with endpoint $x$ in these units. Reweighting by $W_m/W_r$ retains exactly continuations with strictly positive minimum from $x$. Indeed the additional terms are exponentially small or exponentially large according to the sign of the minimum, and $-\log W_r=o_{\PP}(\sqrt m)$ under its own weighting. A tie is null by reflection. The normalizer tends to $\sqrt\epsilon$ by the one-end asymptotic. Hence the continuation under the full weight is Brownian motion conditioned to stay positive, with starting data biased by that survival. As $\epsilon\downarrow0$ the prefix vanishes under the full weight by the fourth-moment bound. The conditional continuation tends to a meander by \eqref{eq:bessel} divided by its value at test one. This identifies every limit by taking successively smaller $\epsilon$ along a diagonal subsequence.

The inward pieces at $k$ use disjoint variables, with $h_k$ unused. The right field correction changes the scaled path by at most $2\max_i|\log h_i|/\sqrt{2n}=o_{\PP}(1)$ even under the two half weights, since their normalized density is $O(n)$ and the log fields have exponential tails. Thus $\log h_i=o_{\PP}(\sqrt n)$ uniformly, which is all that the path argument of Section~\ref{sec:rises} requires. The two half weights again give the independent-meander limit \eqref{eq:two}, hence the two-end and thermal formulas here, including the exact expression in \eqref{eq:box}.

\subsection{Reproducing the numerical bounds}
Changing the order of integration in the scalar equation, with $t=e^r$ on $r<0$, gives
\begin{equation}\label{eq:quad}
 f(s)=1+\int_0^1\min\{s,\tfrac12\log(1+t^2)\}\dd t+
 \int_0^s f(r)\min\{s-r,\tfrac12\log(1+e^{-2r})\}\dd r .
\end{equation}
The last integrand vanishes at $s$. We bound the combined trapezoid error at mesh nodes by $h^2$ for mesh width $h=10^{-4}$. First $0\le f'\le1$ with variation at most one. For $0<s<s_*=\tfrac12\log2$, $f'\le1+2s<2$ and $f''=f(s)-u'(s)e^{u(s)}<0$ since $u'e^u\ge2$. For $s\ge s_*$ we have $f'\le2b(s)\le2s_*$. Hence $f'/f\le2$ throughout, giving $f(s)/f(u(s))\le e^{2(s-u(s))}=u'(s)$ in this latter range. Thus $f''\le0$ throughout and $f'(0+)=1$.

For an integrand $a$ the composite trapezoid error is at most $h^2\operatorname{Var}(a')/8$, using total variation here, by integrating the second derivative measure on each cell against the quadratic kernel of maximum $h^2/8$. The first integrand in \eqref{eq:quad} has derivative variation at most one. The second minimum factor is decreasing, bounded by $1/2$, with derivative bounded in magnitude by one and variation at most $3/2$ (one change to slope $-1$). The product rule bounds the derivative variation of the second integrand by $(1/2+1/2)+(2\cdot3/2+1)=5$. This proves the error bound.

The included \texttt{enclosure.py} uses integers at scale $10^{24}$. At each successive node it evaluates the positive trapezoids with earlier lower or upper bounds, subtracting or adding $h^2$. Sorted saturation thresholds allow prefix summation of constant and affine parts. The code checks their order. It encloses $e^{-2h}$ by alternating Taylor sums of degrees $11,12$, propagates powers with directed rounding and evaluates $\tfrac12\log(1+t)=\operatorname{atanh}(t/(2+t))$ for $0\le t\le1$ by thirty odd powers and a tail bounded by twice the next power. At $R=12$ the remaining increase is at most $2\int_R^\infty b(s)\dd s\le[2(7^R-1)]^{-1}$. The resulting bounds are
\[
 1.380092321060121854303710\le f(\infty)\le1.380092345569987351829192 .
\]
Directed reciprocal squaring gives \eqref{eq:box}.

\section*{Contributions}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\clearpage
\renewcommand{\bibfont}{\small\raggedright}
\setlength{\bibsep}{6pt plus 1pt minus 1pt}
\bibliographystyle{unsrtnat}
\bibliography{paper}
\end{document}